\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array,longtable}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}

\newcommand{\id}{\operatorname{id}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\fh}{\mathfrak h}
\newcommand{\ff}{\mathfrak f}
\newcommand{\fg}{\mathfrak g}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\Nom}{\operatorname{Nom}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\vol}{\mathrm{vol}}

\providecommand{\SL}{\mathrm{SL}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\HH}{\mathbb H}
\hypersetup{pdftitle={One aspherical manifold realizes every computably enumerable mapping degree set},pdfauthor={David Ganz}}

\title{One aspherical manifold realizes every\\ computably enumerable mapping degree set}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For closed oriented manifolds $M$ and $N$ of the same dimension let $D(M,N)$ be the set of degrees of
continuous maps $M\to N$. Every such set contains $0$ and is computably enumerable. We construct one
closed oriented smooth aspherical $9$-manifold $N$, the total space of a bundle of $7$-dimensional
nilmanifolds over a surface of genus two, such that the sets $D(M,N)$, as $M$ runs over the closed
connected oriented smooth $9$-manifolds, are exactly the computably enumerable subsets of $\ZZ$
containing $0$. This answers the first two parts of Question~10.21 of Hexagon~2612.00860; in
particular $\ZZ_{\le 1}$ is a mapping degree set. The target has self-degree set $D(N,N)=\{0,1\}$.
Two commuting unipotent monodromies, whose entries modulo $3$ rule out an orientation-reversing
change of the base, are responsible for this. A source with degree set $k\ZZ$ and finitely many
copies of $N$ glued by surgery along group relations then encode an arbitrary Diophantine
condition. The same method gives targets in every dimension $2m+3$ with $m\ge3$ odd, and, with
products of hyperbolic manifolds, in every dimension at least $19$. A $7$-dimensional target realizes
exactly the symmetric computably enumerable sets containing $0$, which answers the third part of
the question. We prove that any target with this universality property has self-degree set
$\{0,1\}$ and vanishing simplicial volume, that none exists in dimensions $1$ and $2$, and that in
dimension $3$ it would have to be a connected sum. For the $9$-dimensional target, membership of a
fixed nonzero degree is $\Sigma^0_1$-complete, finiteness of $D(M,N)$ is $\Sigma^0_2$-complete and
computability of $D(M,N)$ is $\Sigma^0_3$-complete. For tori the degree sets are subgroups and
decidable.
\end{abstract}

\tableofcontents

\section{Introduction}\label{s:intro}

\subsection{Mapping degree sets}
Let $M$ and $N$ be closed connected oriented manifolds of the same dimension $n$. The
\emph{mapping degree set} of the pair is
\[
D(M,N)=\{\deg f : f\colon M\to N \text{ continuous}\}\subseteq\ZZ ,
\]
and $D(N)=D(N,N)$ is the set of self-degrees of $N$. The determination of $D(M,N)$ is one of the
oldest problems of algebraic topology. In dimension two it was solved by Kneser \cite{Kneser30}: a
closed oriented surface of genus $g\ge1$ receives maps of degree $d\neq0$ from a surface of genus
$h$ only if $h-1\ge |d|(g-1)$, and the resulting sets are either $\ZZ$ or a symmetric interval
$\{-k,\dots,k\}$ \cite[Example~1.5]{NWW23}. In dimension three the theory is governed by
geometrization; see the survey of Wang \cite{Wang02}, the computation of all self-degree sets by
Sun, Wang, Wu and Zheng \cite{SWWZ12}, and the finiteness theorem of Derbez, Sun and Wang
\cite{DSW10}. In higher dimensions the structure of $D(M,N)$ is controlled by rational homotopy
theory when the manifolds are simply connected \cite{DW04,CL15,Amann11}, and by rigidity of
fundamental groups and functorial semi-norms such as the simplicial volume when they are aspherical
\cite{Gromov82,Thurston,CL15}.

Neofytidis, Wang and Wang \cite{NWW23} turned the question around and asked which subsets of $\ZZ$
arise as mapping degree sets. Two necessary conditions are immediate or classical. Every $D(M,N)$
contains $0$, the degree of a constant map. Every $D(M,N)$ is computably enumerable: simplicial
approximation on iterated subdivisions enumerates the degrees, as observed by L\"oh and Uschold
\cite[Proposition~A.1]{LU23}. In the other direction Costoya, Mu\~noz and Viruel proved that every
finite set containing $0$ is a mapping degree set of $3$-manifolds \cite{CMV24}, Neofytidis, Sun,
Tian, Wang and Wang extended this to all dimensions $n\ge3$ \cite{NSTWW24,NSTWW26}, and Costoya,
Mu\~noz, Valverde-Morales and Viruel realized every additive submonoid of $\ZZ$ and every set
obtained from such submonoids by finitely many sums and products \cite{CMVV26}. The survey of
Neofytidis \cite{Neofytidis26} describes the state of the art in mid-2026.

In \cite[Section~10]{Ganz00860} it was shown that every computably enumerable set $A\ni0$ that is
symmetric ($A=-A$) or one-signed ($A\subseteq\ZZ_{\ge0}$ or $A\subseteq\ZZ_{\le0}$) is a mapping
degree set of closed oriented $8$-manifolds \cite[Theorem~10.15]{Ganz00860}, and the following was
asked.

\begin{question}[{\cite[Question~10.21]{Ganz00860}}]\label{q:ganz}
Is every computably enumerable set containing $0$ a mapping degree set? Is $\ZZ_{\le1}$? Do
symmetric computably enumerable sets occur in dimensions below $8$?
\end{question}

The set $\ZZ_{\le1}=\{\dots,-2,-1,0,1\}$ is the simplest set to which none of the earlier methods
applied: it is an arithmetic progression with exactly one positive term, it is neither symmetric nor
one-signed, and it is not closed under the sums and products used in \cite{CMVV26}
\cite[Remark~10.20]{Ganz00860}. Very recently Peng \cite{Peng03117} determined the degree sets of
closed $3$-manifolds into the Heisenberg nilmanifold: they are exactly the computably enumerable
sets containing $0$ that are closed under multiplication by squares. That target has self-degree set
equal to the squares, so it cannot realize $\ZZ_{\le1}$.

\subsection{Main results}
We answer Question~\ref{q:ganz} completely in the first two parts and positively in the third, with
a \emph{fixed} target.

\begin{definition}\label{def:universal}
A closed connected oriented manifold $N$ is a \emph{universal target} if the sets $D(M,N)$, as $M$
ranges over the closed connected oriented smooth manifolds with $\dim M=\dim N$, are exactly the
computably enumerable subsets of $\ZZ$ containing $0$. It is a \emph{symmetric universal target} if
these sets are exactly the symmetric computably enumerable subsets of $\ZZ$ containing $0$.
\end{definition}

\begin{mainthm}\label{thm:A}
There is a closed connected oriented smooth aspherical $9$-manifold $N$ which is a universal target.
More generally, for every odd $m\ge3$ there is such a manifold $N_m$ of dimension $2m+3$. The manifold
$N_m$ is the total space of a smooth fibre bundle over a closed surface of genus two whose fibre is a
$2$-step nilmanifold of dimension $2m+1$, and $D(N_m,N_m)=\{0,1\}$.
\end{mainthm}

In particular $\ZZ_{\le1}$, $\{0\}\cup\{\text{primes}\}\cup\{-2^j:j\ge0\}$, and $\{0\}\cup\mathcal K$
for a creative set $\mathcal K$ are mapping degree sets, all with the same $9$-dimensional target.
Theorem~\ref{thm:A} is proved in Section~\ref{s:universal}; explicit sources for $\ZZ_{\le1}$ and for
several finite and periodic sets are given in Section~\ref{ss:examples}.

\begin{mainthm}\label{thm:B}
There is a closed connected oriented smooth aspherical $7$-manifold $N^{\natural}$ which is a
symmetric universal target. For every even $m\ge4$ the manifold $N_m$ of the construction of
Theorem~\ref{thm:A} is a symmetric universal target of dimension $2m+3$.
\end{mainthm}

Theorem~\ref{thm:B} lowers the dimension $8$ of \cite[Theorem~10.15]{Ganz00860} for symmetric sets and
does so with a fixed target; it is proved in Section~\ref{s:symmetric}.

Products with closed hyperbolic manifolds without orientation-reversing isometries, through a
theorem of Neofytidis, Sun, Tian, Wang and Wang \cite[Theorem~3.3]{NSTWW24}, propagate both
properties to higher dimensions. Combined with obstructions that we prove in
Section~\ref{s:dimensions} this gives the following picture.

\begin{mainthm}\label{thm:C}
\begin{enumerate}
\item Universal targets exist in dimensions $9$, $13$, $17$ and in every dimension $n\ge19$.
Symmetric universal targets exist in dimensions $7$, $11$ and in every dimension $n\ge 15$.
\item If $N$ is a universal target then $D(N,N)=\{0,1\}$; if $N$ is a symmetric universal target
then $D(N,N)=\{-1,0,1\}$. In either case the simplicial volume of $N$ vanishes, $N$ is not strongly
inflexible in the sense of Crowley and L\"oh, and every functorial semi-norm that is finite on
fundamental classes of manifolds vanishes on $[N]$.
\item Neither kind of universal target exists in dimension $1$ or $2$. A universal or symmetric
universal target of dimension $3$ is not prime, and each of its prime summands has infinitely many
self-degrees.
\end{enumerate}
\end{mainthm}

A universal target is a manifold whose degree sets can simulate an arbitrary computation. The
uniformity of our construction makes this precise.

\begin{mainthm}\label{thm:E}
Let $N$ be the $9$-manifold of Theorem~\ref{thm:A}, and let $W_e$ ($e\in\NN$) be a standard
enumeration of the computably enumerable subsets of $\ZZ$. There is a computable sequence of closed
smooth $9$-manifolds $M_e$, given by finite triangulations, with $D(M_e,N)=W_e\cup\{0\}$ for all $e$.
Consequently, for maps into the fixed target $N$:
\begin{enumerate}
\item for each fixed $d\ne0$, the problem ``$d\in D(M,N)$'' is $\Sigma^0_1$-complete; in particular
the existence of a degree-one map onto $N$ is undecidable;
\item ``$D(M,N)=\{0\}$'' is $\Pi^0_1$-complete, ``$D(M,N)$ is finite'' is $\Sigma^0_2$-complete,
``$D(M,N)=\ZZ$'' is $\Pi^0_2$-complete, and ``$D(M,N)$ is cofinite'' and ``$D(M,N)$ is decidable''
are $\Sigma^0_3$-complete;
\item ``$D(M,N)=D(M',N)$'' is $\Pi^0_2$-complete.
\end{enumerate}
For a torus $T^n$, by contrast, every $D(M,T^n)$ is a subgroup $c\ZZ$ with $c$ computable from $M$,
so all these problems are decidable.
\end{mainthm}

Part~(1) concerns the question of Duan and Wang \cite[Section~1]{DW04} whether the existence of a
map of given degree between closed manifolds can be decided. Negative answers with a fixed target
were given before: in \cite[Corollary~10.14]{Ganz00860} for the simply connected targets
$S^2\times S^p\times S^q$ ($p\ge5$, $q\ge p+3$) and sources from a special family, and by Peng \cite[Theorem~1.1]{Peng03117} for
the Heisenberg $3$-manifold and hyperbolic sources. What is new in Theorem~\ref{thm:E} is the
aspherical target in dimension $9$, the completeness of the higher index problems in~(2) and~(3),
and the contrast with tori.

\subsection{The construction}
We describe the $9$-dimensional target; the general case only changes the size of a Jordan block.
Let $H$ be the $2$-step nilpotent group with generators $Y,X_1,X_2,X_3$ and central generators
$c_1,c_2,c_3$, with $[Y,X_i]=c_i$ and all other basic commutators trivial. It is a lattice in a
$7$-dimensional simply connected nilpotent Lie group, and the quotient $L_H$ is a nilmanifold. Let
$J$ be the nilpotent $3\times 3$ Jordan block and put
\[
T_1=I+3J+J^2,\qquad T_2=I+3J^2 .
\]
These commuting matrices act on $H$ by acting on the triples $(X_1,X_2,X_3)$ and $(c_1,c_2,c_3)$ and
fixing $Y$. Over a closed surface $\Sigma$ of genus two with standard generators $q,h,r,s$ we form the
flat $L_H$-bundle over $\Sigma$ minus a disc with monodromies $T_1$ along $q$, $T_2$ along $h$ and
trivial monodromy along $r,s$, and we close it up with a twist by the central circle in the
direction $c_3$. The total space $N$ is a closed aspherical $9$-manifold.

Three features make $N$ universal.

\emph{(i) Rigidity of the base.} Every map $N\to N$ of nonzero degree, and more generally every
homomorphism of the relevant groups whose image of the fibre is ``large'', covers an automorphism
$\sigma$ of $\pi_1\Sigma$, and the degree of $\sigma$ is forced to be $+1$. The proof combines three
ingredients: the twist by $c_3$ forces $\lambda v=\deg\sigma$ for two integers $\lambda,v$ read off
from the fibre; the monodromy relations force the fibre matrix to conjugate $T_1$ into $T_1^aT_2^{b}$
with $\deg\sigma=a$; and reduction modulo $3$ shows that $T_1\equiv I+J^2$ cannot be conjugated into
$T_1^{-1}\equiv I-J^2$ by a unipotent integral matrix of the shape that occurs. This is
Theorem~\ref{t:rigidity}, and it gives $D(N,N)=\{0,1\}$ (Theorem~\ref{t:selfdegree}).

\emph{(ii) A source with degree set $k\ZZ$.} A larger $2$-step lattice $F$ with seventeen generators,
bundled over $\Sigma$ in the same way, carries an invariant rational Lie algebra cycle
$D\in\Lambda^7\ff$ whose image under every admissible map to the fibre of $N$ equals $2n$ times the
fundamental cycle, where $n$ is a free integer parameter. A rational class in the $19$-dimensional
total space, realized up to a multiple by Thom's theorem and made $\pi_1$-isomorphic by surgery, gives
a $9$-manifold $M_0$ with $D(M_0,N)=k\ZZ$ for some $k\ge1$ (Theorem~\ref{t:sourcedegree}), and the
parameter $n$ is visible in the image of a specific element of $\pi_1M_0$.

\emph{(iii) Arithmetic by surgery.} Taking the connected sum of $M_0$, of $k-1$ copies of $N$ and of
copies of $S^1\times S^8$, and imposing finitely many commutator relations by surgery on circles, we
force every homomorphism of nonzero degree to satisfy a prescribed system of polynomial equations in
the parameter $n$ and in $k-1$ bits $t_j\in\{0,1\}$, the degrees of the copies of $N$. The degree is
$kn+\sum_jt_j$, which ranges over every residue class modulo $k$. By the theorem of Davis, Putnam,
Robinson and Matiyasevich every computably enumerable set is the projection of the integer zero set
of a polynomial system, and this gives Theorem~\ref{thm:A}.

The method of \cite[Section~10]{Ganz00860} recovered degrees from cup products on a $3$-manifold,
which forces symmetry or a sign, and the one-signed case needed a gluing lemma of Rong and Wang. Here
the arithmetic is carried by commutator relations in a $2$-step nilpotent group, where the commutator
map is bilinear and therefore computes products, and the sign is controlled by the base.

\subsection{Organization}
Section~\ref{s:prelim} collects the facts about degrees, aspherical targets, connected sums,
surgery and transversality that we use. Section~\ref{s:nil} treats $2$-step nilpotent lattices,
including a self-contained proof that Nomizu's isomorphism is defined over $\QQ$ for the lattices we
use. Section~\ref{s:bundles} constructs the bundles and computes their fundamental groups.
Section~\ref{s:rigidity} proves the rigidity theorem, and Section~\ref{s:degree} computes degrees.
Section~\ref{s:universal} proves Theorem~\ref{thm:A} and gives examples. Section~\ref{s:symmetric}
proves Theorem~\ref{thm:B}. Section~\ref{s:dimensions} proves Theorem~\ref{thm:C}, and
Section~\ref{s:complexity} proves Theorem~\ref{thm:E}. Section~\ref{s:open} lists open problems.

\subsection{Conventions}\label{ss:conventions}
Manifolds are closed, connected, oriented and smooth unless said otherwise; ``map'' means continuous
map. Commutators are $[a,b]=aba^{-1}b^{-1}$. For a group $G$ we write $G_\ab=G/[G,G]$ and
$G_\ab^\QQ=G_\ab\otimes\QQ$. Matrices act on column vectors. The letter $\Sigma$ always denotes a
closed oriented surface of genus two and $\pi=\pi_1\Sigma$. Computability notions follow Rogers
\cite{Rogers67} and Soare \cite{Soare87}; ``c.e.'' abbreviates ``computably enumerable''.
\section{Preliminaries on degrees}\label{s:prelim}

\subsection{Elementary properties}
For a map $f\colon M\to N$ between closed connected oriented $n$-manifolds, $\deg f$ is defined by
$f_*[M]=(\deg f)[N]$ in $H_n(N;\ZZ)$. It depends only on the homotopy class of $f$. Write $-M$ for $M$
with the opposite orientation.

\begin{lemma}\label{l:elementary}
Let $M,N,P$ be closed connected oriented $n$-manifolds.
\begin{enumerate}
\item $0\in D(M,N)$, and $D(-M,N)=D(M,-N)=-D(M,N)$.
\item $D(N,P)\cdot D(M,N)\subseteq D(M,P)$; in particular $D(N,N)\cdot D(M,N)\subseteq D(M,N)$ and
$D(M,N)\cdot D(M,M)\subseteq D(M,N)$.
\item If $N$ admits a self-map of degree $-1$, then $D(M,N)=-D(M,N)$ for every $M$.
\item $D(M,N)$ depends only on the oriented homotopy types of $M$ and $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Constant maps have degree $0$, and reversing an orientation changes the sign of the fundamental
class. Degrees multiply under composition, which gives (2), and (3) is the special case of (2)
with $-1\in D(N,N)$. For (4) compose with orientation-preserving homotopy equivalences.
\end{proof}

Statement (2) is the source of the first obstruction in Theorem~\ref{thm:C}: a target that
realizes the set $\{0,1\}$ must have $D(N,N)\subseteq\{0,1\}$. Following M\"ullner \cite{Mullner09},
$N$ is called \emph{strongly chiral} if $-1\notin D(N,N)$. Following Crowley and L\"oh
\cite[Definition~1.4]{CL15}, $N$ is \emph{inflexible} if $D(N,N)\subseteq\{-1,0,1\}$ and \emph{strongly
inflexible} if $D(M,N)$ is finite for every $M$ of the same dimension.

\subsection{Computable enumerability}
\begin{proposition}[L\"oh--Uschold {\cite[Proposition~A.1]{LU23}}]\label{p:ce}
For closed connected oriented manifolds $M,N$ of the same dimension the set $D(M,N)$ is computably
enumerable. More precisely, there is an algorithm which, given finite simplicial complexes $X,Y$
homotopy equivalent to $M,N$ together with the images of the fundamental classes, enumerates
$D(M,N)$.
\end{proposition}

The proof enumerates all simplicial maps from iterated barycentric subdivisions $X^{(k)}$ to $Y$ and
computes their degrees by simplicial homology; by the simplicial approximation theorem every
homotopy class is represented. The procedure is uniform in the input, which we use in
Section~\ref{s:complexity}. Closed smooth manifolds are triangulable by Whitehead's theorem
\cite{Whitehead40}.

\subsection{Aspherical targets}\label{ss:aspherical}
If $N$ is aspherical with $\pi_1N=\Gamma$, then for every connected CW complex $X$ the map
$f\mapsto f_*$ is a bijection from free homotopy classes $[X,N]$ to $\Hom(\pi_1X,\Gamma)$ modulo
conjugation by $\Gamma$ \cite[Proposition~1B.9]{Hatcher}. Since degrees are conjugation invariant
(inner automorphisms of $\Gamma$ are induced by self-maps of $N$ homotopic to the identity), we may
speak of the degree $\deg\phi$ of a homomorphism $\phi\colon\pi_1M\to\Gamma$. If moreover $M$ admits a
map $j\colon M\to B$ to an aspherical complex $B$ inducing an isomorphism on $\pi_1$, every map $M\to N$
is homotopic to $g\circ j$ where $g\colon B\to N$ induces the corresponding homomorphism; in particular
$\deg(g\circ j)=\langle\omega_N,g_*j_*[M]\rangle$, where $\omega_N\in H^n(N;\ZZ)$ is dual to $[N]$.

\begin{lemma}\label{l:finiteindex}
Let $f\colon M\to N$ have degree $d\ne0$. Then $f_*(\pi_1M)$ has finite index in $\pi_1N$, and this
index divides $d$. In particular, if $d=\pm1$ then $f_*$ is surjective.
\end{lemma}

\begin{proof}
Let $\bar N\to N$ be the covering corresponding to $f_*(\pi_1M)$; then $f$ lifts to $\bar f\colon
M\to\bar N$. If the covering had infinitely many sheets, $\bar N$ would be a noncompact manifold
and $H_n(\bar N;\ZZ)=0$, so $f_*[M]=p_*\bar f_*[M]=0$, contradicting $d\neq0$. If it has $\ell$ sheets,
then $p_*[\bar N]=\ell[N]$ and $\bar f_*[M]=d'[\bar N]$, so $d=\ell d'$. This is the argument of
Epstein \cite{Epstein66}.
\end{proof}

\subsection{The surface group}\label{ss:surface}
Let $\Sigma$ be a closed oriented surface of genus two and
\[
\pi=\pi_1\Sigma=\langle q,h,r,s\mid [q,h][r,s]\rangle .
\]
We use the following standard facts; see \cite{LyndonSchupp} and \cite[Chapter~6]{Thurston}. The group
$\pi$ is torsion-free and word-hyperbolic, being the fundamental group of a closed hyperbolic surface.

\begin{lemma}\label{l:surface}
\begin{enumerate}
\item The centralizer of a nontrivial element of $\pi$ is infinite cyclic. Every nilpotent subgroup
of $\pi$ is cyclic.
\item If $x,y\in\pi$ do not commute, then the only element of $\pi$ commuting with both is $1$.
\item A subgroup of finite index $\ell>1$ in $\pi$ is the fundamental group of a closed surface of
genus $\ell+1$ and cannot be generated by fewer than $2\ell+2$ elements. A nontrivial normal
subgroup of a finite index subgroup of $\pi$ is not cyclic.
\item Every endomorphism of $\pi$ whose image has finite index is an automorphism.
\item The degree of every self-map of $\Sigma$ lies in $\{-1,0,1\}$. A self-map of nonzero degree
induces an automorphism of $\pi$.
\item The generators $r$ and $s$ do not commute.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) In a torsion-free hyperbolic group the centralizer of a nontrivial element is cyclic, and
abelian subgroups are cyclic; a nilpotent subgroup has nontrivial centre if it is nontrivial,
hence is contained in the centralizer of a central element and is cyclic. (2) follows from (1):
an element commuting with $x$ and $y$ and different from $1$ would force $x$ and $y$ into the same
cyclic centralizer. (3) The covering surface has Euler characteristic $-2\ell$, hence genus
$\ell+1$, and its first homology has rank $2\ell+2$. If $\langle z\rangle\ne1$ were normal in a finite
index subgroup $\pi'$, then $\pi'$ would normalize $\langle z\rangle$ and hence lie in a virtually
cyclic subgroup, which is impossible for a non-elementary group. (4) If $\sigma(\pi)$ has index
$\ell$, it is generated by the four elements $\sigma(q),\sigma(h),\sigma(r),\sigma(s)$, so
$2\ell+2\le4$ by (3) unless $\ell=1$. Thus $\sigma$ is surjective, hence an automorphism because
finitely generated residually finite groups are Hopfian \cite{Malcev40}. (5) The simplicial volume
$\|\Sigma\|=4$ is positive and $\|\Sigma\|\ge|\deg f|\,\|\Sigma\|$ \cite{Gromov82}; alternatively this
is Kneser's inequality \cite{Kneser30}. Degree $\pm1$ maps are $\pi_1$-surjective by
Lemma~\ref{l:finiteindex}, hence induce automorphisms by (4). (6) The abelianization of $\pi$ is free
on the images of $q,h,r,s$ and the cup product pairs the duals of $r$ and $s$ nontrivially, so $r$ and
$s$ generate a free subgroup of rank two.
\end{proof}

We need a precise form of the classical fact that degrees of surface maps can be read off from
central extensions. Let $E$ be the group with presentation
\[
E=\langle \tilde q,\tilde h,\tilde r,\tilde s,z\mid z \text{ central},\ [\tilde q,\tilde h][\tilde r,\tilde s]=z\rangle .
\]
It is a central extension $1\to\langle z\rangle\to E\to\pi\to1$ in which $z$ has infinite order: $E$ is the
fundamental group of the unit tangent bundle-like circle bundle of Euler number $\pm1$ over $\Sigma$,
and the fibre injects by the homotopy sequence.

\begin{lemma}\label{l:centralext}
Let $\sigma\colon\pi\to\pi$ be an endomorphism induced by a map of degree $\epsilon$. Choose arbitrary
elements $w_q,w_h,w_r,w_s\in E$ projecting to $\sigma(q),\sigma(h),\sigma(r),\sigma(s)$. Then
\[
[w_q,w_h][w_r,w_s]=z^{\epsilon}.
\]
\end{lemma}

\begin{proof}
The left side lies in $\langle z\rangle$ because it projects to $\sigma([q,h][r,s])=1$, and it does not
depend on the choice of the lifts, because changing a lift by a central element does not change a
commutator. The central extension $E$ corresponds to a class $e\in H^2(\pi;\ZZ)\cong\ZZ$ with
$\langle e,[\Sigma]\rangle=1$ \cite[Section~IV.3]{Brown}. The assignment $x\mapsto w_x$ on generators
defines a homomorphism from the free group $\langle q,h,r,s\rangle$ to $E$ lifting $\sigma$, and the value
of the relator under such a lift is the evaluation of the pulled back class $\sigma^*e$ on the
fundamental class of the one-relator presentation complex, which is $\Sigma$. Thus the exponent is
$\langle\sigma^*e,[\Sigma]\rangle=\langle e,\sigma_*[\Sigma]\rangle=\epsilon$. For the identity endomorphism
the statement is the defining relation of $E$, and the normalization of $e$ is fixed by it.
\end{proof}

\begin{lemma}\label{l:surfacedegree}
Let $\chi=(\chi_1,\chi_2)\colon\pi\to\ZZ^2$ send $q,h$ to the standard basis vectors and $r,s$ to $0$.
Let $\sigma$ be an endomorphism of $\pi$ induced by a map of degree $\epsilon$ such that
$\chi(\sigma(r))=\chi(\sigma(s))=0$, and write $\chi(\sigma(q))=(a,b)$ and $\chi(\sigma(h))=(c,d)$. Then
$\epsilon=ad-bc$.
\end{lemma}

\begin{proof}
The classes $\chi_1,\chi_2\in H^1(\Sigma;\ZZ)$ satisfy $\langle\chi_1\cup\chi_2,[\Sigma]\rangle=1$ (they are dual
to the symplectic pair $q,h$), while $\chi_i\cup\chi_i=0$. Since $\chi\circ\sigma$ is a homomorphism to
an abelian group vanishing on $r$ and $s$, we have $\sigma^*\chi_1=a\chi_1+c\chi_2$ and
$\sigma^*\chi_2=b\chi_1+d\chi_2$. Hence
$\epsilon\langle\chi_1\cup\chi_2,[\Sigma]\rangle=\langle\sigma^*\chi_1\cup\sigma^*\chi_2,[\Sigma]\rangle=ad-bc$.
\end{proof}

\subsection{Connected sums}
\begin{lemma}\label{l:connsum}
Let $N$ be an aspherical closed $n$-manifold, $n\ge3$, and let $M=M_1\#\cdots\#M_r$. Then maps
$M\to N$ correspond, up to homotopy, to $r$-tuples of homomorphisms $\phi_i\colon\pi_1M_i\to\pi_1N$
modulo a simultaneous conjugation in each coordinate, and the degree of the map is
$\sum_i\deg\phi_i$. In particular $D(M,N)=D(M_1,N)+\cdots+D(M_r,N)$.
\end{lemma}

\begin{proof}
For $n\ge3$ van Kampen's theorem gives $\pi_1M=\pi_1M_1*\cdots*\pi_1M_r$, and the pinch map $p\colon
M\to M_1\vee\cdots\vee M_r$ induces this isomorphism and satisfies $p_*[M]=\sum_i[M_i]$. Since $N$ is
aspherical, every map $M\to N$ is homotopic to $g\circ p$ where $g$ restricts to maps $g_i\colon M_i\to
N$, and conversely every tuple $(g_i)$ (after moving base points) defines such a map. Then
$\deg(g\circ p)=\sum_i\deg g_i$. Homomorphisms from a free product are tuples of homomorphisms, and
each $\deg\phi_i$ is conjugation invariant.
\end{proof}

\subsection{Realization of classes by manifolds with prescribed fundamental group}
\begin{theorem}[Thom {\cite{Thom54}}]\label{t:thom}
For every space $K$ having the homotopy type of a CW complex and every class $z\in H_n(K;\QQ)$
there are an integer $k\ge1$, a closed oriented smooth $n$-manifold $X$ and a map $f\colon X\to K$ with
$f_*[X]=kz$.
\end{theorem}

Indeed the natural map $\Omega^{SO}_n(K)\otimes\QQ\to H_n(K;\QQ)$ is surjective; see also
\cite[Section~3]{CL15}, where this is used for the same purpose.

\begin{lemma}\label{l:surgery}
Let $n\ge5$, let $B$ be a connected CW complex whose fundamental group $G$ is finitely presented, and
let $X$ be a closed oriented smooth $n$-manifold with a map $f\colon X\to B$. Then there are a closed connected oriented smooth
$n$-manifold $X'$ and a map $f'\colon X'\to B$ such that $f'_*$ is an isomorphism on $\pi_1$ and
$f'_*[X']=f_*[X]$.
\end{lemma}

\begin{proof}
If $X$ is disconnected, join its components by tubes, i.e.\ form the connected sum along arcs; the
map extends over the tubes because $B$ is path connected, and the image of the fundamental class
is unchanged because the connected sum is bordant over $B$ to the disjoint union. Next, choose
loops $\gamma_1,\dots,\gamma_g$ in $B$ generating $G$ and form $X\#\#_i(S^1\times S^{n-1})$, mapping the
$i$-th summand to $B$ through the projection to $S^1$ followed by $\gamma_i$; the new summands
contribute $0$ to the fundamental class image because their maps factor through a circle. Now
$f_*$ is surjective. Its kernel is the normal closure of finitely many elements
$\kappa_1,\dots,\kappa_\ell$, because $\pi_1X$ is finitely generated and $G$ is finitely presented: if
$G=\langle x_1,\dots,x_g\mid\varrho_1,\dots,\varrho_\ell\rangle$, choose preimages of the $x_i$ and express
the images of the generators of $\pi_1X$ as words in the $x_i$; the resulting relators, together with
the $\varrho_i$ evaluated on the chosen preimages, normally generate the kernel. Represent the $\kappa_i$ by disjoint embedded
circles (general position, $n\ge3$). Their normal bundles are orientable of rank $n-1$ over a circle,
hence trivial; choose framings compatible with the orientation. Surgery along these framed circles
produces a cobordism $W$ from $X$ to $X'$ obtained by attaching $2$-handles. The map extends over $W$
because each $\kappa_i$ is null-homotopic in $B$, so $f'_*[X']=f_*[X]$. Removing a circle of
codimension $n-1\ge3$ does not change $\pi_1$, and gluing in $D^2\times S^{n-2}$ with $n-2\ge2$ kills
exactly the normal closure of the circle by van Kampen. Hence $\pi_1X'=\pi_1X/\langle\langle\kappa_1,
\dots,\kappa_\ell\rangle\rangle\cong G$.
\end{proof}

This is the standard first step of surgery below the middle dimension \cite[Chapter~1]{Wall}; the
lemma is also used in \cite[Section~3]{CL15} and \cite[Section~10]{Ganz00860}.

\subsection{Degrees of maps into fibre bundles}
Let $p\colon E\to\Sigma$ be a smooth fibre bundle with closed connected oriented fibre $F$ over a closed
oriented surface. Orient $E$ by the rule ``base first, then fibre''. For $x\in\Sigma$ let
$i_x\colon E_x\to E$ be the inclusion of the fibre. The \emph{fibre intersection} homomorphism
\[
i_x^!\colon H_k(E;\QQ)\to H_{k-2}(E_x;\QQ)
\]
is the composite of $H_k(E)\to H_k(E,E\smallsetminus E_x)$, excision to a tubular neighbourhood
$E_x\times D^2$, and the Thom isomorphism. It is the Poincar\'e dual of restriction:
$i_x^!(\xi\cap[E])=i_x^*\xi\cap[E_x]$ \cite[Chapter~VI]{Bredon}. If $j\colon P\to E$ is a smooth map
from a closed oriented manifold for which $x$ is a regular value of $p\circ j$, then
\begin{equation}\label{eq:umkehr}
i_x^!\,(j_*[P])=(j|_{P_x})_*[P_x],\qquad P_x=(p\circ j)^{-1}(x),
\end{equation}
with $P_x$ oriented as a preimage: the normal orientation is pulled back from $\Sigma$ and then the
orientation of $P_x$ is the one for which ``normal first, then $P_x$'' is the orientation of $P$
\cite[Chapter~VI]{Bredon}. Moreover, transport along a path from $x$ to $x'$ identifies $i_x^!$
with $i_{x'}^!$ up to the monodromy of the bundle.

\begin{lemma}\label{l:fibredegree}
Let $p\colon E\to\Sigma$ and $p'\colon E'\to\Sigma$ be smooth bundles with closed connected oriented fibres of
the same dimension, oriented as above, and let $g\colon E\to E'$ be a smooth map with $p'\circ g=\sigma\circ
p$ for a smooth map $\sigma\colon\Sigma\to\Sigma$ of degree $\epsilon$. Let $j\colon P\to E$ be a smooth map from a
closed oriented manifold of dimension $\dim E'$. Suppose that the monodromy of $E$ fixes
$i_x^!(j_*[P])$ and the monodromy of $E'$ preserves the orientation of the fibre. Then
\[
\deg(g\circ j)=\epsilon\cdot\langle (g_x)_*\,i_x^!(j_*[P]),[E'_{\sigma(x)}]^*\rangle ,
\]
where $g_x\colon E_x\to E'_{\sigma(x)}$ is the restriction of $g$ and $[E'_y]^*$ is dual to the fundamental
class of the fibre.
\end{lemma}

\begin{proof}
Choose $y\in\Sigma$ which is a regular value of $\sigma$ and such that each of the finitely many points
$x_1,\dots,x_\ell$ of $\sigma^{-1}(y)$ is a regular value of $p\circ j$; such $y$ exist by Sard's theorem.
Then $y$ is a regular value of $p'\circ g\circ j=\sigma\circ p\circ j$ and $Q=(\sigma p j)^{-1}(y)$ is the
disjoint union of the $P_{x_i}=(pj)^{-1}(x_i)$, where the preimage orientation of $P_{x_i}$ for
$\sigma pj$ is $\sgn_{x_i}(\sigma)$ times its preimage orientation for $pj$.

Put $f=g\circ j$ and choose $z\in E'_y$ which is a regular value of $f|_Q\colon Q\to E'_y$. At $u\in
f^{-1}(z)\subseteq Q$ the differential $df_u$ maps $T_uQ=\ker d(p'f)_u$ isomorphically onto
$T_zE'_y=\ker dp'_z$, and the induced map on the quotients $T_uP/T_uQ\to T_zE'/T_zE'_y\cong T_y\Sigma$ is
$d(p'f)_u$, an isomorphism. Hence $z$ is a regular value of $f$, and, with the orientation
conventions above, the local degree of $f$ at $u$ equals the local degree of $f|_Q$ at $u$.
Summing over $f^{-1}(z)$ gives $\deg f=\deg(f|_Q\colon Q\to E'_y)$. By \eqref{eq:umkehr} and the
previous paragraph,
\[
\deg(f|_Q)=\sum_i\sgn_{x_i}(\sigma)\,\langle (g_{x_i})_*\,i_{x_i}^!(j_*[P]),[E'_y]^*\rangle .
\]
Transport along paths identifies each summand with the one at a fixed base point $x$; the
hypotheses on the monodromies make the identification independent of the paths. Since
$\sum_i\sgn_{x_i}(\sigma)=\epsilon$, the lemma follows.
\end{proof}

\subsection{Diophantine representation}
\begin{theorem}[Davis--Putnam--Robinson--Matiyasevich {\cite{DPR61,Matiyasevich70,Davis73}}]\label{t:mrdp}
For every c.e.\ set $R\subseteq\ZZ^k$ there is a polynomial $P\in\ZZ[x_1,\dots,x_k,y_1,\dots,y_l]$ with
$R=\{x\in\ZZ^k:\exists y\in\ZZ^l,\ P(x,y)=0\}$. The polynomial can be computed from a c.e.\ index of $R$.
\end{theorem}

The classical statement is for subsets of $\NN^k$ with natural number unknowns
\cite{Matiyasevich93}. Integer unknowns are reduced to natural ones by writing each integer
as a difference of two naturals, and natural unknowns to integer ones by Lagrange's four-square
theorem; an integer relation $R\subseteq\ZZ^k$ is handled by coding each integer coordinate as a
pair of naturals.

\begin{definition}\label{def:circuit}
An \emph{arithmetic circuit system} in the variables $v_1,\dots,v_p$ is a finite list of equations,
each of one of the forms
\[
v_a=m\ (m\in\ZZ),\qquad v_a=v_b+v_c,\qquad v_a=v_b,\qquad v_a=v_bv_c .
\]
\end{definition}

\begin{lemma}\label{l:circuit}
For every c.e.\ $R\subseteq\ZZ^k$ there is an arithmetic circuit system in variables
$v_1,\dots,v_p$ ($p\ge k$) such that $R$ is the set of $(v_1,\dots,v_k)$ over all integer solutions.
The system is computable from an index of $R$.
\end{lemma}

\begin{proof}
Take $P$ from Theorem~\ref{t:mrdp}. Introduce one variable for every intermediate value in an
evaluation of $P$ by additions and multiplications from the variables and the constants
(coefficients and $-1$), and add the equation that the variable holding the value of $P$ equals the
variable holding the constant $0$.
\end{proof}
\section{Two-step nilpotent lattices}\label{s:nil}

\subsection{Groups defined by a bilinear map}\label{ss:bilinear}
Let $\beta\colon\ZZ^p\times\ZZ^q\to\ZZ^r$ be bilinear. On $\ZZ^p\times\ZZ^q\times\ZZ^r$ define
\begin{equation}\label{eq:law}
(u,v,w)\cdot(u',v',w')=(u+u',\,v+v',\,w+w'+\beta(u,v')).
\end{equation}
This is associative, the identity is $(0,0,0)$ and $(u,v,w)^{-1}=(-u,-v,-w+\beta(u,v))$. Denote the
group by $G(\beta)$, and denote by $G_\RR(\beta)$ the Lie group on $\RR^{p+q+r}$ with the same formula
for the real extension of $\beta$. The elements $(0,0,w)$ are central, and since
$(u,v,w)(u',v',w')$ and $(u',v',w')(u,v,w)$ differ only in the last coordinate,
\begin{equation}\label{eq:commutator}
[(u,v,w),(u',v',w')]=(0,0,\beta(u,v')-\beta(u',v)).
\end{equation}
Thus $G(\beta)$ is torsion-free and nilpotent of class at most two, and $G_\RR(\beta)$ is a simply
connected nilpotent Lie group containing $G(\beta)$ as a discrete subgroup. The cube $[0,1)^{p+q+r}$
is a fundamental domain for the action of $G(\beta)$ on $G_\RR(\beta)$ by left multiplication, because
left multiplication by $(a,b,c)$ is the affine map
\begin{equation}\label{eq:affine}
(u,v,w)\mapsto(u+a,\,v+b,\,w+c+\beta(a,v)),
\end{equation}
which preserves the integer lattice and has unipotent integral linear part. Hence $G(\beta)$ is a
cocompact lattice and
\[
L(\beta)=G(\beta)\backslash G_\RR(\beta)
\]
is a compact nilmanifold of dimension $p+q+r$. Its fundamental group is $G(\beta)$ and it is aspherical.

\begin{lemma}\label{l:liealg}
The Lie algebra $\fg(\beta)$ of $G_\RR(\beta)$ is $\RR^p\oplus\RR^q\oplus\RR^r$ with bracket
\[
[(u,v,w),(u',v',w')]=(0,0,\beta(u,v')-\beta(u',v)),
\]
and $\exp(u,v,w)=(u,v,w+\tfrac12\beta(u,v))$. The $\QQ$-span of $\log G(\beta)$ is $\fg_\QQ(\beta)=
\QQ^{p+q+r}$, a rational form of $\fg(\beta)$.
\end{lemma}

\begin{proof}
The curve $t\mapsto(tu,tv,tw+\tfrac{t^2}2\beta(u,v))$ is a one-parameter subgroup by \eqref{eq:law}, with
velocity $(u,v,w)$ at $t=0$. Comparing \eqref{eq:commutator} for $\exp(tX)$ and $\exp(sX')$ gives the
bracket as the coefficient of $ts$. Finally $\log(u,v,w)=(u,v,w-\frac12\beta(u,v))$ has rational
coordinates for integral $(u,v,w)$, and the span contains the standard basis.
\end{proof}

Every homomorphism $\phi\colon G(\beta)\to G(\beta')$ extends uniquely to a homomorphism of Lie groups
$\Phi\colon G_\RR(\beta)\to G_\RR(\beta')$, by Malcev's rigidity theorem \cite{Malcev49}
\cite[Theorem~2.11]{Raghunathan}. Its differential $L_\phi=d\Phi$ is a Lie algebra homomorphism with
$L_\phi(\log\gamma)=\log\phi(\gamma)$; in particular $L_\phi$ maps $\fg_\QQ(\beta)$ into $\fg_\QQ(\beta')$.
The map $\Phi$ descends to a smooth map
\[
f_\phi\colon L(\beta)\to L(\beta'),\qquad G(\beta)x\mapsto G(\beta')\Phi(x),
\]
which induces $\phi$ on fundamental groups (based at the identity cosets). By asphericity every map
$L(\beta)\to L(\beta')$ inducing $\phi$ is homotopic to $f_\phi$.

We shall only use groups for which $\beta$ is \emph{full}, i.e.\ the values of $\beta$ span $\ZZ^r$.
Then $[G(\beta),G(\beta)]=0\times0\times\ZZ^r$, the abelianization is $G(\beta)_\ab=\ZZ^p\times\ZZ^q$, and
the commutator induces the \emph{commutator pairing}
\[
\omega\colon G(\beta)_\ab\times G(\beta)_\ab\to\ZZ^r,\qquad
\omega((u,v),(u',v'))=\beta(u,v')-\beta(u',v),
\]
which we extend to $G(\beta)_\ab^\QQ$. Two elements of $G(\beta)$ commute if and only if their images in
$G(\beta)_\ab$ are $\omega$-orthogonal. For $\phi$ as above, $L_\phi$ induces $\phi_\ab\otimes\QQ$ on
$\fg/[\fg,\fg]=G_\ab^\QQ$ and the restriction of $\phi\otimes\QQ$ on the centre part $\QQ^r$; and
$\omega'(\phi_\ab x,\phi_\ab x')=\phi(\omega(x,x'))$, where $\phi$ on the right is the restriction to
$[G(\beta),G(\beta)]$.

\subsection{The Heisenberg-type groups $H_m$}\label{ss:Hm}
For $m\ge1$ let $\beta_H\colon\ZZ\times\ZZ^m\to\ZZ^m$, $\beta_H(s,t)=st$, and $H_m=G(\beta_H)$. Write
\[
Y=(1,0,0),\qquad X_i=(0,e_i,0),\qquad c_i=(0,0,e_i)\qquad(1\le i\le m).
\]
Then $[Y,X_i]=c_i$, all other commutators of generators are trivial, the $c_i$ are central, and
$H_m$ has the presentation with generators $Y,X_i,c_i$ and these relations (collect an arbitrary
word into the normal form $Y^aX^bc^w$ using \eqref{eq:law}). Its Lie algebra $\fh_m$ has basis
$y,x_1,\dots,x_m,z_1,\dots,z_m$ with $[y,x_i]=z_i$, and $\dim\fh_m=2m+1$. We identify
$(H_m)_\ab^\QQ=\QQ\oplus\QQ^m$, with coordinates $(s,t)$, and the centre $Z(H_m)\otimes\QQ$ with
$\QQ^m$. The commutator pairing is
\[
\omega((s,t),(s',t'))=st'-s't\in\QQ^m .
\]
Let $W=\{s=0\}=\QQ^m$ be the \emph{horizontal} subspace. We call an element of $H_m$, or a vector of
$(H_m)_\ab^\QQ$, horizontal if its $s$-coordinate vanishes.

\begin{lemma}\label{l:isotropic}
Let $m\ge1$.
\begin{enumerate}
\item If $x=(s,t)$ with $s\ne0$, then $\{x':\omega(x,x')=0\}=\QQ x$.
\item A subspace $V\subseteq(H_m)_\ab^\QQ$ on which $\omega$ vanishes either has dimension at most one
or is contained in $W$. The subspace $W$ itself is isotropic, so the maximal isotropic subspaces of
dimension at least two are exactly the subspaces of $W$.
\item The pairing $\omega$ has trivial radical.
\item If $K\le H_m$ is a subgroup whose image spans $(H_m)_\ab^\QQ$, then the centralizer of $K$ in $H_m$
is $Z(H_m)=\langle c_1,\dots,c_m\rangle$.
\item If $x=(s,t)$ and $w\in W$, then $\omega(x,w)=sw$. In particular, for a horizontal $w$ and an
element $g$ with $s$-coordinate $\lambda$, the commutator $[g,w]$ has central coordinates $\lambda w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $st'=s't$ then $t'=(s'/s)t$, so $x'=(s'/s)x$. (2) If $V$ contains a vector with $s\ne0$,
then $V$ is contained in its orthogonal, which is a line by (1). On $W$ the pairing is $0\cdot t'-0\cdot
t=0$. (3) If $\omega(x,\cdot)=0$ then $x$ is orthogonal to $(1,0)$, giving $t=0$, and to $(0,e_1)$,
giving $s=0$. (4) An element centralizing $K$ has image orthogonal to a spanning set, hence zero by
(3), so it lies in $[H_m,H_m]=Z(H_m)$; conversely central elements centralize. (5) is the formula for
$\omega$.
\end{proof}

\subsection{The groups $F_m$}\label{ss:Fm}
Let $\beta_F\colon\ZZ^2\times(\ZZ^m\times\ZZ^m)\to\ZZ^m\times\ZZ^m\times\ZZ^m$ be
\[
\beta_F((u_1,u_2),(a,b))=(u_1b,\ u_1a-u_2b,\ u_2a),
\]
and $F_m=G(\beta_F)$, a lattice of rank $5m+2$. Name the generators
\[
U_1,U_2;\quad A_i,B_i;\quad C_i,R_i,S_i\qquad(1\le i\le m),
\]
where $U_1=((1,0),0,0)$, $A_i=(0,(e_i,0),0)$, $B_i=(0,(0,e_i),0)$ and $C_i,R_i,S_i$ are the standard
basis vectors of the three central blocks. By \eqref{eq:commutator} the only nontrivial commutators of
generators are
\begin{equation}\label{eq:Frel}
[U_1,B_i]=C_i,\qquad [U_1,A_i]=R_i,\qquad [U_2,B_i]=R_i^{-1},\qquad [U_2,A_i]=S_i ,
\end{equation}
and $\beta_F$ is full. In the Lie algebra $\ff_m$ (basis written with the same letters) the brackets are
$[U_1,B_i]=C_i$, $[U_1,A_i]=R_i$, $[U_2,B_i]=-R_i$, $[U_2,A_i]=S_i$.

\subsection{Matrix actions}\label{ss:matrixaction}
For $T\in\GL_m(\ZZ)$ define $\alpha_T$ on $H_m$ by
\[
\alpha_T(s,t,w)=(s,Tt,Tw),
\]
and on $F_m$ by
\[
\alpha_T((u_1,u_2),(a,b),(w_C,w_R,w_S))=((u_1,u_2),(Ta,Tb),(Tw_C,Tw_R,Tw_S)).
\]
Since $\beta_H(s,Tt)=T\beta_H(s,t)$ and $\beta_F(u,(Ta,Tb))=T\beta_F(u,(a,b))$ blockwise, \eqref{eq:law}
shows that $\alpha_T$ is an automorphism, and $\alpha_{TT'}=\alpha_T\alpha_{T'}$. The same formulas define
automorphisms of $G_\RR(\beta)$, which descend to diffeomorphisms of the nilmanifolds $L_H=L(\beta_H)$
and $L_F=L(\beta_F)$ preserving orientation when $\det T=1$ (the linear map in the coordinates of
\eqref{eq:law} has determinant $(\det T)^2$, respectively $(\det T)^5$). On abelianizations $\alpha_T$
fixes $Y$, $U_1$, $U_2$ and acts on the vectors $(X_i)$, $(A_i)$, $(B_i)$ by $T$; on the centre it acts
by $T$ on each block. On Lie algebras $\alpha_T$ acts by the same matrices.

Right multiplication by a central element $(0,0,w)$ of $G_\RR(\beta)$ equals left multiplication by it,
so for $\tau\in\RR^r$ the map $\mu_\tau(x)=x\cdot(0,0,\tau)$ descends to a diffeomorphism of
$L(\beta)$ isotopic to the identity, and $\mu_\tau=\id$ for $\tau\in\ZZ^r$. Thus $\theta\mapsto
\mu_{\theta w}$ ($\theta\in[0,1]$) is a loop of diffeomorphisms for each $w\in\ZZ^r$, and it commutes
with every $\alpha_T$ that fixes $w$.

\subsection{Rational Nomizu isomorphism}\label{ss:nomizu}
Let $\fg=\fg(\beta)$ and let $\Lambda^\bullet\fg^*$ carry the Chevalley--Eilenberg differential. Left
invariant differential forms on $G_\RR(\beta)$ descend to $L(\beta)$ and give an inclusion
$\Lambda^\bullet\fg^*\hookrightarrow\Omega^\bullet(L(\beta))$ of differential graded algebras.

\begin{theorem}[Nomizu {\cite{Nomizu54}}]\label{t:nomizu}
The inclusion induces an isomorphism $H^\bullet(\fg;\RR)\to H^\bullet(L(\beta);\RR)$.
\end{theorem}

The rational version is well known (for instance it follows from Hasegawa's description of the
minimal model of a nilmanifold \cite{Hasegawa89}); we give a direct proof for the groups
$G(\beta)$, because we need to know that a specific class is rational.

\begin{proposition}\label{p:ratnomizu}
Let $\Lambda^\bullet\fg_\QQ^*\subset\Lambda^\bullet\fg^*$ be the forms with rational values on the
rational basis. Nomizu's isomorphism maps $H^\bullet(\fg_\QQ)$ isomorphically onto the image of
$H^\bullet(L(\beta);\QQ)$ in $H^\bullet(L(\beta);\RR)$.
\end{proposition}

\begin{proof}
In the coordinates \eqref{eq:law} the left-invariant $1$-forms dual to the standard basis at the
identity are
\[
du_i,\qquad dv_j,\qquad dw_k-\sum_{i,j}\beta^k_{ij}u_i\,dv_j ,
\]
where $\beta^k_{ij}$ are the integral structure constants of $\beta$; invariance is checked with
\eqref{eq:affine}. Hence every element of $\Lambda^\bullet\fg_\QQ^*$ is a form with polynomial
coefficients with rational coefficients.

Let $\xi\in H_k(L(\beta);\ZZ)$ be represented by a singular cycle $\sum n_\sigma\sigma$. For each simplex
$\sigma$ choose a lift $\tilde\sigma\colon\Delta^k\to\RR^{p+q+r}$; lifts of faces differ from the faces of
lifts by deck transformations, which are the integral affine maps \eqref{eq:affine}. The straight-line
homotopy from $\tilde\sigma$ to the affine simplex spanned by its vertices commutes with affine maps
and with taking faces, so it descends to a chain homotopy on the subcomplex spanned by the faces of
the $\sigma$'s; thus $\xi$ is represented by a cycle of projections of affine simplices. Next choose,
for each of the finitely many vertex points $x\in L(\beta)$, a lift $\tilde x$ and a rational point
$\tilde x'$, and move every lift $\gamma\tilde x$ to $\gamma\tilde x'$ along the straight segment; since
$\gamma$ is affine and integral, this is equivariant and $\gamma\tilde x'$ is rational. Moving the
vertices of the affine simplices along these segments is again compatible with faces and deck
transformations. Hence $\xi$ is represented by a cycle of projections of affine simplices with
rational vertices. The integral of a polynomial form with rational coefficients over such a simplex is
rational. Therefore every closed $\eta\in\Lambda^k\fg_\QQ^*$ has rational periods, and its class lies in
the image of $H^k(L(\beta);\QQ)$.

The map $H^k(\fg_\QQ)\to H^k(L(\beta);\QQ)$ so obtained becomes Nomizu's isomorphism after tensoring
with $\RR$, since the Chevalley--Eilenberg complex is defined over $\QQ$ and
$H^k(\fg_\QQ)\otimes\RR=H^k(\fg;\RR)$. It is therefore injective, and both sides have the same dimension.
\end{proof}

Dually we obtain an isomorphism
\[
\Nom\colon H_\bullet(\fg_\QQ)\to H_\bullet(L(\beta);\QQ),\qquad
\langle[\eta],\Nom(D)\rangle=\eta(D),
\]
for closed $\eta\in\Lambda^k\fg_\QQ^*$ and cycles $D\in\Lambda^k\fg_\QQ$,
where $H_\bullet(\fg_\QQ)$ is the homology of $\Lambda^\bullet\fg_\QQ$ with the Chevalley--Eilenberg boundary
\[
\partial(x_1\wedge\dots\wedge x_k)=\sum_{a<b}(-1)^{a+b}[x_a,x_b]\wedge x_1\wedge\cdots\widehat{x_a}\cdots
\widehat{x_b}\cdots\wedge x_k ,
\]
which is the transpose of the Chevalley--Eilenberg differential up to the usual sign convention. For a
lattice homomorphism $\phi$ the pull-back $f_\phi^*$ maps left-invariant forms to left-invariant forms
by $L_\phi^*$, so
\begin{equation}\label{eq:nomnatural}
(f_\phi)_*\Nom(D)=\Nom(\Lambda^kL_\phi(D)).
\end{equation}

\subsection{Duality for unimodular Lie algebras}\label{ss:duality}
A Lie algebra $\fg$ of dimension $N$ is unimodular if $\tr\operatorname{ad}_x=0$ for all $x$; nilpotent
Lie algebras are unimodular. Fix $\vol\in\Lambda^N\fg^*$ nonzero and write
$\iota_{x_1\wedge\cdots\wedge x_k}=\iota_{x_k}\circ\cdots\circ\iota_{x_1}$ for contraction.

\begin{lemma}\label{l:koszul}
If $\fg$ is unimodular, then the map $\Phi\colon\Lambda^k\fg\to\Lambda^{N-k}\fg^*$, $\Phi(D)=\iota_D\vol$,
is an isomorphism with $d\,\Phi(D)=\pm\Phi(\partial D)$, the sign depending only on $k$ and $N$.
Moreover, for $\eta\in\Lambda^k\fg^*$ and $D\in\Lambda^k\fg$,
\[
\eta\wedge\iota_D\vol=\pm\eta(D)\vol,
\]
again with a sign depending only on $k$ and $N$.
\end{lemma}

\begin{proof}
This is Koszul's duality \cite{Koszul50}; we indicate the computation. Let $e_1,\dots,e_N$ be a basis
with dual basis $e^1,\dots,e^N$ and structure constants $[e_i,e_j]=\sum_kc^k_{ij}e_k$. The
Chevalley--Eilenberg differential is $d=-\tfrac12\sum_{i,j,k}c^k_{ij}\,e^i\wedge e^j\wedge\iota_{e_k}$.
Under $\Phi$, exterior multiplication by $e^i$ on forms corresponds up to a sign depending on the degree
to contraction by $e^i$ on multivectors, and contraction by $e_k$ on forms corresponds to exterior
multiplication by $e_k$. Hence $\Phi^{-1}d\Phi$ is, up to a global sign, the operator
$\tfrac12\sum c^k_{ij}\iota_{e^i}\iota_{e^j}(e_k\wedge\cdot)$. Moving $e_k\wedge$ to the left produces
$\tfrac12\sum c^k_{ij}e_k\wedge\iota_{e^i}\iota_{e^j}$, which is $\pm\partial$, and the commutator
terms $\sum_{i,j}c^i_{ij}\iota_{e^j}$ and $\sum_{i,j}c^j_{ij}\iota_{e^i}$, which vanish because
$\sum_ic^i_{ij}=\tr\operatorname{ad}_{e_j}=0$. The second statement is linear in $\eta$ and $D$, and for
basis elements it is the elementary identity $e^I\wedge\iota_{e_J}\vol=\pm\delta_{IJ}\vol$.
\end{proof}

\subsection{Degrees of maps between nilmanifolds}
\begin{lemma}\label{l:nildegree}
Let $\phi\colon G(\beta)\to G(\beta)$ be an endomorphism. Then $\deg f_\phi=\det L_\phi$.
\end{lemma}

\begin{proof}
Let $\vol\in\Lambda^N\fg^*$ be the left-invariant volume form. Then $f_\phi^*\vol=(\det L_\phi)\vol$, and
$\int_{L(\beta)}f_\phi^*\vol=\deg f_\phi\int_{L(\beta)}\vol$.
\end{proof}

For different lattices of the same dimension we use the following normalization. Let
$\mathrm{top}_\fh\in\Lambda^{2m+1}\fh_{m,\QQ}$ be the wedge of the standard basis $y,x_1,\dots,x_m,
z_1,\dots,z_m$. By Proposition~\ref{p:ratnomizu} there is a rational number $c_H\ne0$ with
\begin{equation}\label{eq:cH}
\Nom(\mathrm{top}_\fh)=c_H\,[L_H].
\end{equation}
The value of $c_H$ plays no role; it will be absorbed into the multiplier $k$ of
Theorem~\ref{t:sourcedegree}.
\section{Nilmanifold bundles over the genus-two surface}\label{s:bundles}

\subsection{The monodromy matrices}\label{ss:monodromy}
Fix $m\ge3$. Let $J\in M_m(\ZZ)$ be the nilpotent Jordan block, $Je_1=0$ and $Je_i=e_{i-1}$ for
$2\le i\le m$, so $J$ is strictly upper triangular with ones on the first superdiagonal, $J^m=0$ and
$J^{m-1}\ne0$. Put
\[
T_1=I+3J+J^2,\qquad T_2=I+3J^2 .
\]
Both are unipotent integral matrices of determinant one, they are polynomials in $J$ and hence commute,
and their inverses are integral polynomials in $J$.

\begin{lemma}\label{l:matrices}
Let $m\ge3$.
\begin{enumerate}
\item $T_1^aT_2^b=I$ for integers $a,b$ only if $a=b=0$.
\item For all $a,b$, $T_1^aT_2^b=I+3aJ+(\text{terms in }J^2,J^3,\dots)$, and the vectors fixed by both
$T_1$ and $T_2$ are the multiples of $e_1$.
\item Every $T_1^aT_2^b$ preserves the flag $\ker J\subset\ker J^2\subset\cdots$, with
$\ker J^i=\langle e_1,\dots,e_i\rangle$, and preserves the last coordinate: $(T_1^aT_2^bv)_m=v_m$.
\item The nilpotency index of $T_2-I=3J^2$ is $\lceil m/2\rceil$, and that of $T_1^aT_2^b-I$ is $m$
whenever $a\ne0$.
\item Modulo $3$, $T_1\equiv I+J^2$ and $T_2\equiv I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(2) The binomial expansions give $T_1^a=I+3aJ+O(J^2)$ for $a\in\ZZ$ (using the inverse series for
negative $a$) and $T_2^b=I+O(J^2)$. The common fixed vectors lie in $\ker(T_1-I)=\ker J(3I+J)=\ker J$,
as $3I+J$ is invertible over $\QQ$. (1) If $T_1^aT_2^b=I$ then $3aJ$ is the $J$-coefficient, so $a=0$,
and then $T_2^b=I+3bJ^2=I$ forces $b=0$ because $J^2\ne0$. (3) Polynomials in $J$ are upper
triangular with constant diagonal, and the constant term here is $1$. (4) $(3J^2)^k=3^kJ^{2k}$ vanishes
exactly when $2k\ge m$. If $a\ne0$, then $T_1^aT_2^b-I=3aJ\cdot u$ with $u=I+O(J)$ invertible and
commuting with $J$, so its $(m-1)$-st power is $(3a)^{m-1}J^{m-1}u^{m-1}\ne0$. (5) is clear.
\end{proof}

Let $\chi=(\chi_1,\chi_2)\colon\pi\to\ZZ^2$ be as in Lemma~\ref{l:surfacedegree} and define
\[
\rho\colon\pi\to\GL_m(\ZZ),\qquad\rho(\gamma)=T_1^{\chi_1(\gamma)}T_2^{\chi_2(\gamma)} .
\]
It is a homomorphism because $T_1,T_2$ commute, and $\rho(q)=T_1$, $\rho(h)=T_2$, $\rho(r)=\rho(s)=I$.
By Lemma~\ref{l:matrices}(1), $\rho$ is injective on $\pi_\ab$ modulo the span of $r,s$; that is,
$\rho(\gamma)=I$ if and only if $\chi(\gamma)=0$.

\subsection{The bundle construction}\label{ss:construction}
Let $\beta$ be one of $\beta_H,\beta_F$ (for the parameter $m$), let $L=L(\beta)$, and let $w$ be an
element of the central lattice $0\times0\times\ZZ^r$. Write $\Sigma=\Sigma^\circ\cup D$ where
$\Sigma^\circ$ is $\Sigma$ minus an open disc, so $\pi_1\Sigma^\circ$ is free on $q,h,r,s$ and the
boundary circle represents $[q,h][r,s]$. Let
\[
E^\circ=\widetilde{\Sigma^\circ}\times_{\pi_1\Sigma^\circ}L ,
\]
where $\pi_1\Sigma^\circ$ acts on $L$ through $\gamma\mapsto\alpha_{\rho(\gamma)}$ (here $\rho$ is composed
with $\pi_1\Sigma^\circ\to\pi$). This is a flat $L$-bundle over $\Sigma^\circ$. The identity coset is fixed
by every $\alpha_T$, so it defines a flat section. The holonomy along the boundary is
$\alpha_{\rho([q,h][r,s])}=\id$, so the flat structure trivializes $E^\circ|_{\partial\Sigma^\circ}\cong S^1\times L$.
Glue $D\times L$ to $E^\circ$ along the diffeomorphism
\[
\psi\colon\partial D\times L\to E^\circ|_{\partial\Sigma^\circ}\cong S^1\times L,\qquad
\psi(\theta,x)=(\theta,\mu_{\theta w}(x))\qquad(\theta\in\RR/\ZZ),
\]
which is well defined because $\mu_w=\id$ (Section~\ref{ss:matrixaction}). The result is a closed smooth
manifold $E=E(\beta,w)$ with a smooth fibre bundle projection $p\colon E\to\Sigma$ and fibre $L$.

\begin{proposition}\label{p:bundlegroup}
\begin{enumerate}
\item $E$ is aspherical and orientable. With the orientation ``base first, then fibre'' the
monodromy of $p$ preserves the orientation of the fibre.
\item The fibre inclusion induces an injection $G(\beta)\to\pi_1E$ with normal image and quotient $\pi$.
\item There is a sign $\epsilon_0\in\{1,-1\}$, depending only on the orientation conventions and not
on $\beta$ or $w$, such that $\pi_1E(\beta,\epsilon_0w)$ has the presentation with generators those of
$G(\beta)$ and $\tilde q,\tilde h,\tilde r,\tilde s$, and relations
\begin{enumerate}
\item the relations of $G(\beta)$;
\item $\tilde xg\tilde x^{-1}=\alpha_{\rho(x)}(g)$ for $x\in\{q,h,r,s\}$ and $g$ a generator of $G(\beta)$;
\item $[\tilde q,\tilde h][\tilde r,\tilde s]=w$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Base and fibre are aspherical, so the homotopy sequence shows $\pi_k(E)=0$ for $k\ge2$. The
monodromy acts by the diffeomorphisms $\alpha_T$ with $\det T=1$, which preserve the orientation of $L$
(Section~\ref{ss:matrixaction}), and the clutching map $\psi$ is isotopic to the identity on each
fibre. Hence the fibre orientation is consistent and $E$ is orientable.

(2) This follows from the homotopy sequence, since $\pi_2\Sigma=0$.

(3) The space $E^\circ$ fibres over $\Sigma^\circ\simeq S^1\vee S^1\vee S^1\vee S^1$ and has a section, so
$\pi_1E^\circ=G(\beta)\rtimes\langle q,h,r,s\rangle$ with the free generators acting through
$\alpha_\rho$; with the usual conventions, conjugation by the lift $\tilde x$ along the flat section is
$\alpha_{\rho(x)}$. The boundary $\partial E^\circ\cong S^1\times L$ has $\pi_1=\ZZ\times G(\beta)$, where the
circle factor is carried by the flat section along the boundary, representing
$[\tilde q,\tilde h][\tilde r,\tilde s]$, and the second factor maps identically to the fibre. In
$D\times L$, whose fundamental group is $G(\beta)$, the circle $\partial D\times\{x_0\}$ is mapped by
$\psi$ to the loop $\theta\mapsto(\theta,\mu_{\theta w}(x_0))$; its image in $\pi_1(D\times L)=G(\beta)$ is
the class of the fibre loop $\theta\mapsto\mu_{\theta w}(x_0)$. This loop lifts to the path
$\theta\mapsto(0,0,\theta w)$ from the identity to the deck element $w$, so its class is $w^{\epsilon_0}$
with a sign $\epsilon_0$ fixed by the conventions for deck transformations and for the direction of the
boundary circle, independent of $\beta$ and $w$. By van Kampen's theorem $\pi_1E(\beta,w)$ is obtained
from $\pi_1E^\circ$ by adding the relation $[\tilde q,\tilde h][\tilde r,\tilde s]=w^{\epsilon_0}$
(the boundary loop of $E^\circ$ and the loop $\psi(\partial D\times x_0)$ bound the disc $D\times x_0$ after
the identification). Replacing $w$ by $\epsilon_0w$ gives (3).
\end{proof}

\begin{definition}\label{def:NB}
For $m\ge3$ put
\[
N_m=E(\beta_H,\epsilon_0c_m),\qquad \Gamma_m=\pi_1N_m;\qquad B_m=E(\beta_F,\epsilon_0C_m),\qquad
\Lambda_m=\pi_1B_m ,
\]
with the sign $\epsilon_0$ of Proposition~\ref{p:bundlegroup}(3), so that the surface relation reads
$[\tilde q,\tilde h][\tilde r,\tilde s]=c_m$, respectively $C_m$. Thus $\dim N_m=2m+3$, $\dim B_m=5m+4$,
$N_m$ has fibre $L_H=L(\beta_H)$ and $B_m$ has fibre $L_F=L(\beta_F)$. The fibre subgroups are $H=H_m\le
\Gamma_m$ and $F=F_m\le\Lambda_m$. We write $p_N\colon N_m\to\Sigma$ and $p_B\colon B_m\to\Sigma$ for the
projections and $\varpi\colon\Gamma_m\to\pi$, $\varpi\colon\Lambda_m\to\pi$ for the induced quotient maps.
For $m=3$ we write $N=N_3$, $\Gamma=\Gamma_3$, $B=B_3$, $\Lambda=\Lambda_3$.
\end{definition}

The defining relations of $\Gamma_m$ are therefore
\begin{equation}\label{eq:Gammarel}
\begin{gathered}
[Y,X_i]=c_i,\ \text{other commutators of }Y,X_i,c_i\text{ trivial};\\
\tilde qY\tilde q^{-1}=Y,\quad \tilde qX_i\tilde q^{-1}=\textstyle\prod_jX_j^{(T_1)_{ji}},\quad
\tilde qc_i\tilde q^{-1}=\textstyle\prod_jc_j^{(T_1)_{ji}};\quad\text{the same for }\tilde h\text{ with }T_2;\\
\tilde r,\tilde s\text{ commute with }Y,X_i,c_i;\qquad [\tilde q,\tilde h][\tilde r,\tilde s]=c_m ,
\end{gathered}
\end{equation}
and those of $\Lambda_m$ are the same with $F_m$ in place of $H_m$, the matrices acting on each of the
families $(A_i),(B_i),(C_i),(R_i),(S_i)$, and with $C_m$ in place of $c_m$.

\subsection{Structure of $\Gamma_m$}\label{ss:structure}
\begin{lemma}\label{l:conjaction}
Let $\gamma\in\Gamma_m$. Conjugation by $\gamma$ preserves $H$, acts on $H_\ab$ and on $Z(H)$ by
$\rho(\varpi(\gamma))$, and therefore preserves the $s$-coordinate of $H_\ab$, the horizontal subspace $W$,
and the last coordinates of the horizontal and central parts. The same holds in $\Lambda_m$ for $F$,
with $\rho(\varpi(\gamma))$ acting on the blocks of $F_\ab$ and $Z(F)$.
\end{lemma}

\begin{proof}
Write $\gamma=g\,w(\tilde q,\tilde h,\tilde r,\tilde s)$ with $g\in H$ and $w$ a word. Conjugation by
the word acts by $\alpha_{\rho(\varpi\gamma)}$, and conjugation by $g$ is inner in the $2$-step nilpotent
group $H$, hence trivial on $H_\ab$ and on $Z(H)$. The last statement follows from
Lemma~\ref{l:matrices}(3).
\end{proof}

\begin{lemma}\label{l:quotient}
Let $N'\le\Gamma_m$ be the subgroup generated by $X_1,\dots,X_{m-1},c_1,\dots,c_{m-1}$. Then $N'$ is
normal in $\Gamma_m$, and in $\bar\Gamma=\Gamma_m/N'$:
\begin{enumerate}
\item the image $\bar H$ of $H$ is the Heisenberg group on $\bar Y,\bar X_m,\bar c_m$ with $[\bar Y,\bar
X_m]=\bar c_m$, and $\bar c_m$ has infinite order;
\item the images of $\tilde q,\tilde h,\tilde r,\tilde s$ commute with $\bar H$;
\item the subgroup generated by the images of $\tilde q,\tilde h,\tilde r,\tilde s$ and $\bar c_m$ is
isomorphic to the group $E$ of Lemma~\ref{l:centralext}, with $z=\bar c_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
The span of $e_1,\dots,e_{m-1}$ is invariant under $T_1,T_2$ (Lemma~\ref{l:matrices}(3)), so the
relations \eqref{eq:Gammarel} show that conjugation by the lifts preserves $N'$. Inside $H$, $N'\cap H=
N'$ is the subgroup of elements $(0,t,w)$ with $t_m=w_m=0$; it contains $[Y,X_i]=c_i$ for $i<m$ and is
normal in $H$ by \eqref{eq:commutator}. Hence $N'$ is normal and $\bar H=H/N'$ is the group of elements
$(s,t_m,w_m)$ with the Heisenberg law, proving (1). Modulo $\langle e_1,\dots,e_{m-1}\rangle$ the matrices
$T_1,T_2$ act trivially on $e_m$, so (2) follows from \eqref{eq:Gammarel}. For (3), $\bar c_m$ is
central in $\bar\Gamma$ by (2), and the defining relation of $E$ holds by the last relation of
\eqref{eq:Gammarel}; thus there is a homomorphism $E\to\bar\Gamma$ sending $z$ to $\bar c_m$. Its composite
with $\bar\Gamma\to\pi$ is the projection of $E$, so its kernel lies in $\langle z\rangle$, and it is
injective on $\langle z\rangle$ by (1).
\end{proof}

\begin{remark}\label{r:dimensions}
For $m=3$ the fibre $L_H$ has dimension $7$ and $N=N_3$ has dimension $9$; the fibre $L_F$ has
dimension $17$ and $B=B_3$ has dimension $19$. The manifold $B$ is not a target: it carries the
rational homology class that produces the source $M_0$ in Section~\ref{s:degree}.
\end{remark}

\subsection{The nine-dimensional target in coordinates}\label{ss:explicit}
For the reader's convenience we write out the case $m=3$. Here
\[
J=\begin{pmatrix}0&1&0\\0&0&1\\0&0&0\end{pmatrix},\qquad
T_1=\begin{pmatrix}1&3&1\\0&1&3\\0&0&1\end{pmatrix},\qquad
T_2=\begin{pmatrix}1&0&3\\0&1&0\\0&0&1\end{pmatrix},
\]
\[
T_1^{-1}=\begin{pmatrix}1&-3&8\\0&1&-3\\0&0&1\end{pmatrix},
\]
where $T_1^{-1}=I-(3J+J^2)+(3J+J^2)^2=I-3J+8J^2$. The group $\Gamma=\Gamma_3$ is generated by eleven
elements $Y,X_1,X_2,X_3,c_1,c_2,c_3,\tilde q,\tilde h,\tilde r,\tilde s$ with the relations
\begin{gather*}
[Y,X_i]=c_i,\quad [X_i,X_j]=1,\quad c_i\ \text{central in}\ H;\\
\tilde qY\tilde q^{-1}=Y,\quad \tilde qX_1\tilde q^{-1}=X_1,\quad \tilde qX_2\tilde q^{-1}=X_1^3X_2,\quad
\tilde qX_3\tilde q^{-1}=X_1X_2^3X_3,\\
\tilde qc_1\tilde q^{-1}=c_1,\quad \tilde qc_2\tilde q^{-1}=c_1^3c_2,\quad
\tilde qc_3\tilde q^{-1}=c_1c_2^3c_3,\\
\tilde hY\tilde h^{-1}=Y,\quad \tilde hX_1\tilde h^{-1}=X_1,\quad \tilde hX_2\tilde h^{-1}=X_2,\quad
\tilde hX_3\tilde h^{-1}=X_1^3X_3,\\
\tilde hc_1\tilde h^{-1}=c_1,\quad \tilde hc_2\tilde h^{-1}=c_2,\quad\tilde hc_3\tilde h^{-1}=c_1^3c_3,\\
\tilde r,\tilde s\ \text{commute with}\ Y,X_i,c_i,\qquad [\tilde q,\tilde h][\tilde r,\tilde s]=c_3 .
\end{gather*}
The first line presents the $7$-dimensional lattice $H$; the second through fifth lines encode the
monodromy, and the last line the clutching. The abelianization of $\Gamma$ is easily computed. The
elements $c_i$ are commutators and die. The relations $\tilde qX_2\tilde q^{-1}X_2^{-1}=X_1^3$,
$\tilde qX_3\tilde q^{-1}X_3^{-1}=X_1X_2^3$ and $\tilde hX_3\tilde h^{-1}X_3^{-1}=X_1^3$ give
$3\bar X_1=0$ and $\bar X_1+3\bar X_2=0$, and all other relations become trivial. Hence
\[
\Gamma_\ab\cong\ZZ^{6}\oplus\ZZ/9,
\]
generated freely by $\bar Y,\bar X_3,\bar q,\bar h,\bar r,\bar s$, with $\bar X_2$ of order $9$ and $\bar X_1=-3\bar X_2$.
In particular $b_1(N)=6$; the torsion $\ZZ/9$ reflects the factor $3$ in $T_1$ and $T_2$.

Let us also see Theorem~\ref{t:rigidity} at work for $m=3$. Suppose a frame-full $\phi$ had base
character matrix $\left(\begin{smallmatrix}-1&0\\ b&1\end{smallmatrix}\right)$, i.e.\ $\epsilon=-1$. Then
$B_0T_1B_0^{-1}=T_1^{-1}T_2^{\,b}=I-3J+(8+3b)J^2$, while $K_0=B_0JB_0^{-1}$ satisfies $K_0^2=J^2$ and
\[
3K_0+K_0^2=-3J+(8+3b)J^2 ,
\]
so $3K_0=-3J+(7+3b)J^2$ and $K_0=-J+\tfrac{7+3b}{3}J^2$. Since $3\nmid7+3b$, the matrix $K_0$ is not
integral, whereas $B_0\in\GL_3(\ZZ)$ forces $K_0$ to be integral. This is the mod-$3$ obstruction in
its simplest form. With $a=1$ the same computation gives $3K_0=3J+3bJ^2$, i.e.\ $K_0=J+bJ^2$, which
is integral. Writing $B_0$ as an upper triangular matrix with diagonal $(\beta,\beta,\beta)$, a direct
computation shows that $B_0J=(J+bJ^2)B_0$ holds exactly for
\[
B_0=\beta\begin{pmatrix}1&x&y\\0&1&x-b\\0&0&1\end{pmatrix},\qquad x,y\in\ZZ ,
\]
and then $B_0J^2B_0^{-1}=K_0^2=J^2$ is automatic. So, at the level of the
intertwining matrices, every character matrix $\left(\begin{smallmatrix}1&0\\ b&1\end{smallmatrix}\right)$ is
compatible with the fibre, and no matrix of determinant $-1$ is.
\section{Rigidity of homomorphisms into $\Gamma_m$}\label{s:rigidity}

Throughout this section $m\ge3$, and $G$ is one of the groups $\Gamma_m,\Lambda_m$ with fibre subgroup
$K=H$, respectively $K=F$. The \emph{frame} of $G$ is the tuple
\[
(u;b_1,\dots,b_m)=(Y;X_1,\dots,X_m)\quad\text{or}\quad(U_1;B_1,\dots,B_m),
\]
and we put $d_i=[u,b_i]$, so $d_i=c_i$, respectively $d_i=C_i$. The \emph{unindexed letters} of $K$
are $Y$, respectively $U_1,U_2$; they are fixed by every $\alpha_T$. The \emph{indexed letters} are the
$X_i$, respectively the $A_i,B_i$; they pairwise commute.

Let $\phi\colon G\to\Gamma_m$ be a homomorphism with $\phi(K)\subseteq H$. Then $\phi$ induces an
endomorphism $\sigma$ of $\pi=G/K=\Gamma_m/H$ with $\varpi\circ\phi=\sigma\circ\varpi$. Since $\Sigma$ is a
$K(\pi,1)$, $\sigma$ is induced by a self-map of $\Sigma$, unique up to homotopy, and we call its degree
$\epsilon=\epsilon(\phi)$ the \emph{base degree} of $\phi$. Let
\[
L=\phi_\ab\otimes\QQ\colon K_\ab^\QQ\to H_\ab^\QQ
\]
be the induced linear map. We say that $\phi$ is \emph{full} if $L$ is surjective, and
\emph{frame-full} if $L(u),L(b_1),\dots,L(b_m)$ span $H_\ab^\QQ$. Frame-full maps are full.

\subsection{Intertwining}
\begin{lemma}\label{l:intertwine}
For every $\gamma\in G$,
\[
L\circ\rho_K(\varpi\gamma)=\rho_H(\sigma\varpi\gamma)\circ L ,
\]
where $\rho_K(x)$ and $\rho_H(x)$ denote the action of $\alpha_{\rho(x)}$ on $K_\ab^\QQ$ and $H_\ab^\QQ$.
\end{lemma}

\begin{proof}
Apply $\phi$ to $\gamma k\gamma^{-1}$ ($k\in K$) and use Lemma~\ref{l:conjaction} in $G$ and in
$\Gamma_m$.
\end{proof}

Let $B_0\in M_m(\ZZ)$ be the matrix whose columns are the horizontal parts of $L(b_1),\dots,L(b_m)$,
i.e.\ the $t$-coordinates in $H_\ab=\ZZ\oplus\ZZ^m$. When the $L(b_i)$ are horizontal, the restriction of
Lemma~\ref{l:intertwine} to the span of the $b_i$ (on which $\rho_K(x)$ acts by $\rho(x)$) reads
\begin{equation}\label{eq:intertwineB}
B_0\,\rho(x)=\rho(\sigma(x))\,B_0\qquad(x\in\pi).
\end{equation}

\begin{lemma}\label{l:basechar}
If $\phi$ is full, then $\chi(\sigma(r))=\chi(\sigma(s))=0$, and $\chi\circ\sigma=M\chi$ for the matrix
$M=\left(\begin{smallmatrix}a&c\\ b&d\end{smallmatrix}\right)$ with $\chi(\sigma(q))=(a,b)$ and
$\chi(\sigma(h))=(c,d)$. Moreover $\epsilon=\det M=ad-bc$.
\end{lemma}

\begin{proof}
Since $\rho(r)=I$, Lemma~\ref{l:intertwine} gives $L=\rho_H(\sigma(r))\circ L$; as $L$ is onto,
$\rho_H(\sigma(r))$ is the identity on $H_\ab^\QQ$, so $\rho(\sigma(r))=I$ and $\chi(\sigma(r))=0$ by
Lemma~\ref{l:matrices}(1). The same holds for $s$. The homomorphism $\chi\circ\sigma$ to the abelian group
$\ZZ^2$ vanishes on $r,s$ and on commutators, so it is determined by its values on $q,h$, which gives
$\chi\circ\sigma=M\chi$. The formula for $\epsilon$ is Lemma~\ref{l:surfacedegree}.
\end{proof}

\subsection{The rigidity theorem}
\begin{theorem}\label{t:rigidity}
Let $\phi\colon G\to\Gamma_m$ be a full homomorphism with $\phi(K)\subseteq H$. The following are
equivalent:
\begin{enumerate}
\item[(i)] the base degree $\epsilon$ is nonzero;
\item[(ii)] $\phi$ is frame-full.
\end{enumerate}
If they hold, then:
\begin{enumerate}
\item $\epsilon=1$, $\sigma$ is an automorphism of $\pi$, and $\chi\circ\sigma=\left(\begin{smallmatrix}1&0\\
b&1\end{smallmatrix}\right)\chi$ for some $b\in\ZZ$;
\item $L(u)=(\lambda,\mu e_1)$ with $\lambda\in\{1,-1\}$ and $\mu\in\ZZ$; for $G=\Lambda_m$ also
$L(U_2)=-n\,L(U_1)$ for some $n\in\ZZ$;
\item every $L(b_i)$ is horizontal, $B_0\in\GL_m(\ZZ)$ is upper triangular, and all its diagonal
entries equal $\lambda$;
\item $B_0T_1B_0^{-1}=T_1T_2^{\,b}$ and $B_0T_2B_0^{-1}=T_2$;
\item for $G=\Lambda_m$, every $L(A_i)$ is horizontal and $L(A_i)=n\,L(B_i)$.
\end{enumerate}
\end{theorem}

The proof occupies the rest of this subsection. We first record what each hypothesis gives about the
frame.

\begin{lemma}\label{l:framefull}
If $\phi$ is frame-full, then the $L(b_i)$ are horizontal, $B_0$ is invertible over $\QQ$, the
$s$-coordinate of $L(u)$ is nonzero, and $\epsilon\ne0$.
\end{lemma}

\begin{proof}
The $b_i$ pairwise commute, so their images span an $\omega$-isotropic subspace $V$. Since $L(u)$ and $V$
together span the $(m+1)$-dimensional space $H_\ab^\QQ$, $\dim V\ge m\ge2$, so $V\subseteq W$ by
Lemma~\ref{l:isotropic}(2), whence $V=W$, $B_0$ is invertible and $L(u)\notin W$. By
Lemma~\ref{l:basechar} and \eqref{eq:intertwineB} with $x=h$ and $x=q$,
\[
B_0T_2B_0^{-1}=T_1^{\,c}T_2^{\,d},\qquad B_0T_1B_0^{-1}=T_1^{\,a}T_2^{\,b}.
\]
Conjugate matrices have the same nilpotency index after subtracting $I$. By
Lemma~\ref{l:matrices}(4) the first identity forces $c=0$ (the index of $T_2-I$ is
$\lceil m/2\rceil<m$), and then $d\ne0$ because $T_2\ne I$. The second identity forces $a\ne0$. Hence
$\epsilon=ad-bc=ad\ne0$.
\end{proof}

\begin{lemma}\label{l:basedegnonzero}
If $\epsilon\ne0$, then $\sigma$ is an automorphism, $M\in\GL_2(\ZZ)$, $\epsilon=\pm1$, and
$\rho(\sigma(\pi))=\rho(\pi)=\langle T_1,T_2\rangle$. Moreover the unindexed letters of $K$ map into the
plane $P=\{(s,\mu e_1)\}\subseteq H_\ab^\QQ$, the indexed letters span $W$, and some unindexed letter $u^*$
has $L(u^*)\notin W$.
\end{lemma}

\begin{proof}
By Lemma~\ref{l:surface}(5), $\epsilon=\pm1$ and $\sigma$ is an automorphism. Then $\chi\circ\sigma$ is
surjective onto $\ZZ^2$, so $M$ is invertible over $\ZZ$ and $\rho(\sigma(\pi))=\rho(\pi)$. An unindexed
letter $k$ is fixed by $\rho_K(x)$ for every $x$, so $L(k)$ is fixed by $\rho_H(\sigma(x))$ for all $x$,
i.e.\ by $T_1$ and $T_2$; by Lemma~\ref{l:matrices}(2) $L(k)\in P$. The restriction of $\omega$ to $P$ is
$\omega((s,\mu e_1),(s',\mu'e_1))=(s\mu'-s'\mu)e_1$, which is nondegenerate; since the unindexed letters
commute, their images span an isotropic subspace of $P$, which has dimension at most one. As $\phi$ is
full, the images $V$ of the indexed letters satisfy $\dim V\ge m$; they commute, so $V$ is isotropic and
$V=W$ by Lemma~\ref{l:isotropic}(2). Since $L$ is onto and $V\subseteq W$, some unindexed letter has image
outside $W$.
\end{proof}

\begin{lemma}[the surface relation]\label{l:surfacerel}
If $\epsilon\ne0$, then the $m$-th central coordinate of $\phi(d_m)$ equals $\epsilon$.
\end{lemma}

\begin{proof}
For $x\in\{q,h,r,s\}$ write $\phi(\tilde x)=g_x\,w_x$, where $w_x$ is a word in the standard lifts
$\tilde q,\tilde h,\tilde r,\tilde s$ of $\Gamma_m$ representing $\sigma(x)\in\pi$ and $g_x\in H$; this is
possible since $\varpi(\phi(\tilde x))=\sigma(x)$.

Let $u^*$ be the unindexed letter of Lemma~\ref{l:basedegnonzero} and $g^*=\phi(u^*)\in H$; its image in
$H_\ab$ is $(\lambda^*,\mu^*e_1)$ with $\lambda^*\ne0$. In $G$ the lift $\tilde x$ commutes with $u^*$,
because $\alpha_T$ fixes the unindexed letters exactly. Hence $\phi(\tilde x)$ commutes with $g^*$. Put
$k=w_xg^*w_x^{-1}$. By Lemma~\ref{l:conjaction}, $k$ and $g^*$ have the same image in $H_\ab$ (namely a
vector of $P$, which is fixed by $\rho$) and the same $m$-th central coordinate. In the $2$-step group
$H$ we have $g_xkg_x^{-1}=[g_x,k]\,k$, so $g_xkg_x^{-1}=g^*$ gives that the $m$-th coordinate of
$\omega(\bar g_x,(\lambda^*,\mu^*e_1))$ vanishes, where $\bar g_x=(s_x,t_x)$ is the image of $g_x$ in
$H_\ab$. That coordinate equals $s_x\mu^*(e_1)_m-\lambda^*(t_x)_m=-\lambda^*(t_x)_m$ because $m\ge2$.
Hence $(t_x)_m=0$ for all four $x$.

Pass to $\bar\Gamma=\Gamma_m/N'$ of Lemma~\ref{l:quotient}. The images $\bar g_x$ lie in the subgroup
$\langle\bar Y,\bar c_m\rangle$ of $\bar H$, which is abelian and commutes with the images $\bar w_y$ of all
words in the lifts (Lemma~\ref{l:quotient}(2)). Therefore
\[
[\bar g_q\bar w_q,\bar g_h\bar w_h][\bar g_r\bar w_r,\bar g_s\bar w_s]
=[\bar w_q,\bar w_h][\bar w_r,\bar w_s]=\bar c_m^{\,\epsilon},
\]
the last equality by Lemma~\ref{l:centralext} applied inside the copy of $E$ given by
Lemma~\ref{l:quotient}(3). The left side is the image of $\phi([\tilde q,\tilde h][\tilde r,\tilde s])
=\phi(d_m)$, because the surface relation of $G$ reads $[\tilde q,\tilde h][\tilde r,\tilde s]=d_m$
(namely $c_m$, respectively $C_m=[U_1,B_m]$). Since $\phi(d_m)$ is central in $H$, its image in
$\bar H$ is $\bar c_m$ raised to its $m$-th central coordinate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:rigidity}]
(ii)$\Rightarrow$(i) is Lemma~\ref{l:framefull}. Assume (i). By Lemma~\ref{l:basedegnonzero} the frame
letter $u$ maps into $P$, say $L(u)=(\lambda,\mu e_1)$, and $L(b_m)$ is horizontal, because $b_m$ is an
indexed letter and the indexed letters map into $W$. Let $v$ be the $m$-th coordinate of $L(b_m)$. By
Lemma~\ref{l:isotropic}(5) the central coordinates of $\phi(d_m)=[\phi(u),\phi(b_m)]$ are $\lambda L(b_m)$,
so Lemma~\ref{l:surfacerel} gives $\lambda v=\epsilon=\pm1$. As $\lambda,v$ are integers,
$\lambda,v\in\{1,-1\}$.

\emph{Frame-fullness.} The span of $L(b_1),\dots,L(b_m)$ is the image of $B_0$; by \eqref{eq:intertwineB}
and $\rho(\sigma(\pi))=\langle T_1,T_2\rangle$ it is invariant under $T_1$. It contains $x=L(b_m)$ with
$x_m=v\ne0$. The vectors $(T_1-I)^jx=(3J+J^2)^jx$, $0\le j\le m-1$, have $m-j$-th coordinate $3^jv$ and
vanishing coordinates below it, so they span $W$. Hence $B_0$ is invertible and, with
$\lambda\ne0$, $\phi$ is frame-full. This proves (i)$\Rightarrow$(ii), and we may use
Lemma~\ref{l:framefull}: $c=0$ and $\epsilon=ad$, so $a,d\in\{1,-1\}$.

\emph{The conjugate of $J$.} Let $K_0=B_0JB_0^{-1}\in M_m(\QQ)$. From $B_0T_2B_0^{-1}=T_2^{\,d}$ we get
$K_0^2=\tfrac13\big((I+3J^2)^d-I\big)$, and from $B_0T_1B_0^{-1}=T_1^{\,a}T_2^{\,b}$ we get
\[
3K_0+K_0^2=T_1^{\,a}T_2^{\,b}-I=\Pi(J),
\]
where $\Pi(x)=3ax+(\text{higher terms})$ is a polynomial. Since $\Pi(x)$ has a nonzero linear
coefficient, there is a polynomial $\Theta$ with $\Theta(\Pi(x))\equiv x\bmod x^m$, so
$J=\Theta(\Pi(J))$. The matrix $K_0$ commutes with $3K_0+K_0^2=\Pi(J)$, hence with $J$, and the
centralizer of the single Jordan block $J$ is $\QQ[J]$. Thus $K_0=\kappa(J)$ for a polynomial $\kappa$,
and $\kappa(0)=0$ since $K_0$ is nilpotent. Write $\kappa(x)=\kappa_1x+\kappa_2x^2+\cdots$. Comparing
coefficients of $J^2$ in $K_0^2$ (recall $J^2\ne0$ as $m\ge3$) gives $\kappa_1^2=d$, so $d=1$, and then
$K_0^2=J^2$ exactly. Comparing coefficients of $J$ in $3K_0+K_0^2=\Pi(J)$ gives $\kappa_1=a$. In
particular $\epsilon=a$.

\emph{Triangularity.} Since $K_0=J(a+\kappa_2J+\cdots)$ with $a\ne0$, the kernels of $K_0^i$ and $J^i$
coincide. From $B_0J^i=K_0^iB_0$ we get $B_0(\ker J^i)\subseteq\ker K_0^i=\ker J^i$, so $B_0$ is upper
triangular. Let $\beta_1,\dots,\beta_m$ be its diagonal entries. The $(i,i+1)$ entry of $B_0J$ is
$\beta_i$, and that of $K_0B_0$ is $(K_0)_{i,i+1}\beta_{i+1}=a\beta_{i+1}$, since $K_0$ is strictly upper
triangular and $B_0$ upper triangular. Hence $\beta_i=a^{m-i}\beta_m=a^{m-i}v$. All diagonal entries are
$\pm1$ and $B_0$ is integral, so $B_0\in\GL_m(\ZZ)$ and $K_0=B_0JB_0^{-1}$ is integral.

\emph{The sign.} Reduce $B_0T_1B_0^{-1}=T_1^{\,a}T_2^{\,b}$ modulo $3$. The left side is $I+3K_0+K_0^2=
I+3K_0+J^2\equiv I+J^2$. By Lemma~\ref{l:matrices}(5) the right side is congruent to $(I+J^2)^a$. If
$a=-1$, then $(I+J^2)^{-1}=I-J^2+J^4-\cdots$, whose $(1,3)$ entry is $-1$, while the $(1,3)$ entry of
$I+J^2$ is $1$; as $1\not\equiv-1\pmod 3$, this is impossible. Hence $a=1$ and $\epsilon=1$. Now
$\beta_i=v$ for all $i$ and $v=\epsilon/\lambda=\lambda$, which proves (1) (with $c=0$, $a=d=1$), (3)
and (4).

\emph{The remaining letters of $F$.} Let $G=\Lambda_m$. The letters $U_1,U_2$ commute and
$L(U_1)=(\lambda,\mu e_1)$ with $\lambda=\pm1$, so by Lemma~\ref{l:isotropic}(1) $L(U_2)$ is a rational
multiple of $L(U_1)$; comparing $s$-coordinates the multiple is the integer $s(L(U_2))/\lambda$, which we
write as $-n$. This proves (2). Each $A_i$ commutes with every $B_j$, and the $L(B_j)$ span $W$, so
$\omega(L(A_i),w)=s(L(A_i))\,w=0$ for all $w\in W$ and $L(A_i)$ is horizontal. Applying $\phi$ to
$[U_2,B_i]=[U_1,A_i]^{-1}$ and using Lemma~\ref{l:isotropic}(5) gives $-n\lambda L(B_i)=-\lambda L(A_i)$,
which is (5).
\end{proof}

\begin{remark}\label{r:roleof3}
The integer $3$ in $T_1=I+3J+J^2$ and $T_2=I+3J^2$ is what makes the sign visible. The rational
computation only shows $K_0^2=J^2$ and $K_0=aJ+O(J^2)$, which is compatible with either sign of $a$;
integrality of $B_0$ and reduction modulo $3$ then compare $I+J^2$ with $(I+J^2)^a$. Any odd prime
$\ell$ in place of $3$ works in the same way, because only $T_1\equiv I+J^2$, $T_2\equiv I\pmod\ell$ and
$1\not\equiv-1\pmod\ell$ are used; the prime $2$ does not. The finite
check reported in Section~\ref{ss:checks} confirms for $m=3$ that no integral upper triangular matrix
with entries of absolute value at most $4$ conjugates $(T_1,T_2)$ to $(T_1^{-1}T_2^{\,b},T_2^{\pm1})$.
\end{remark}

\subsection{Maps of nonzero degree}
\begin{corollary}\label{c:nonzerodegree}
Let $X$ be a closed oriented manifold of dimension $2m+3$ with a fixed isomorphism $\pi_1X\cong G$, and
let $f\colon X\to N_m$ have nonzero degree. Then $\phi=f_*$ satisfies $\phi(K)\subseteq H$, $\phi$ is
full, and $\epsilon(\phi)\ne0$; consequently all conclusions of Theorem~\ref{t:rigidity} hold.
\end{corollary}

\begin{proof}
By Lemma~\ref{l:finiteindex}, $\phi(G)$ has finite index in $\Gamma_m$, so $\varpi\phi(G)$ has finite
index in $\pi$. The subgroup $\varpi\phi(K)$ is nilpotent and normal in $\varpi\phi(G)$; by
Lemma~\ref{l:surface}(1) it is cyclic, and by Lemma~\ref{l:surface}(3) it is trivial. Hence $\phi(K)
\subseteq H$, and $\phi$ induces $\sigma$ with $\sigma(\pi)=\varpi\phi(G)$ of finite index; by
Lemma~\ref{l:surface}(4) $\sigma$ is an automorphism, so $\epsilon=\pm1$. If $\phi(g)\in H$ then
$\sigma(\varpi g)=1$, so $g\in K$; hence $\phi(K)=\phi(G)\cap H$ has finite index in $H$, and $\phi$ is
full.
\end{proof}
\section{Degrees}\label{s:degree}

Throughout, $m\ge3$ and the notation of Sections~\ref{s:bundles} and~\ref{s:rigidity} is in force.

\subsection{Fibre-preserving representatives}
\begin{lemma}\label{l:fibrepreserving}
Let $E\in\{N_m,B_m\}$ with $\pi_1E=G$ and fibre group $K$, and let $\phi\colon G\to\Gamma_m$ satisfy
$\phi(K)\subseteq H$. Then there are smooth maps $\hat\sigma\colon\Sigma\to\Sigma$ inducing $\sigma$ and
$g\colon E\to N_m$ inducing $\phi$ up to conjugation, with $p_N\circ g=\hat\sigma\circ p_E$. For every
$x\in\Sigma$ and every $\xi\in H_{2m+1}(E_x;\QQ)$,
\[
\langle (g_x)_*\xi,[N_{\hat\sigma(x)}]^*\rangle=\langle (f_{\phi|K})_*\xi,[L_H]^*\rangle ,
\]
where the fibres are identified with $L(\beta)$ by transport along paths from the base points and
$f_{\phi|K}\colon L(\beta)\to L_H$ is the nilmanifold map of Section~\ref{ss:bilinear}.
\end{lemma}

\begin{proof}
Choose a smooth map $\hat\sigma$ inducing $\sigma$ and a map $g'\colon E\to N_m$ inducing $\phi$
(Section~\ref{ss:aspherical}). The maps $p_N\circ g'$ and $\hat\sigma\circ p_E$ induce the same
homomorphism $\sigma\circ\varpi$ up to conjugation, so they are homotopic since $\Sigma$ is aspherical.
By the covering homotopy property of the smooth bundle $p_N$, applied to a smooth homotopy, $g'$ is
homotopic to a smooth map $g$ with $p_N\circ g=\hat\sigma\circ p_E$. With base points and paths
chosen, $g_x$ induces on fundamental groups the restriction of $\phi$ to $K$ followed by conjugation
by an element $\gamma\in\Gamma_m$. Conjugation by $\gamma$ is $\alpha_{\rho(\varpi\gamma)}$ composed with an
inner automorphism of $H$. Inner automorphisms are induced by self-maps of $L_H$ homotopic to the
identity, and $\alpha_T$ with $\det T=1$ acts trivially on $H_{2m+1}(L_H;\QQ)\cong\QQ$. Since $L_H$ is
aspherical, $g_x$ is homotopic to the composite of $f_{\phi|K}$ with these maps, and the formula
follows.
\end{proof}

\subsection{Self-degrees of $N_m$}
\begin{theorem}\label{t:selfdegree}
Let $m\ge3$. Then
\[
D(N_m,N_m)=\begin{cases}\{0,1\}&m\text{ odd},\\ \{-1,0,1\}&m\text{ even}.\end{cases}
\]
More precisely, a homomorphism $\phi\colon\Gamma_m\to\Gamma_m$ has nonzero degree if and only if
$\phi(H)\subseteq H$ and $\phi$ is frame-full, and then $\deg\phi=\lambda^{m+1}$ with $\lambda$ as in
Theorem~\ref{t:rigidity}.
\end{theorem}

\begin{proof}
If $\deg\phi\ne0$, Corollary~\ref{c:nonzerodegree} and Theorem~\ref{t:rigidity} apply. Conversely let
$\phi(H)\subseteq H$ with $\phi$ frame-full; then $\epsilon=1$ by Theorem~\ref{t:rigidity}. Let
$L_\phi\colon\fh_m\to\fh_m$ be the Lie algebra map of $\phi|_H$. By Theorem~\ref{t:rigidity}(2),(3),
\begin{gather*}
L_\phi(y)=\lambda y+\mu x_1+(\text{central}),\qquad L_\phi(x_i)=\textstyle\sum_jB_{0,ji}x_j+(\text{central}),\\
L_\phi(z_i)=[L_\phi(y),L_\phi(x_i)]=\lambda\textstyle\sum_jB_{0,ji}z_j .
\end{gather*}
In the ordered basis $(y,x_1,\dots,x_m,z_1,\dots,z_m)$ the matrix of $L_\phi$ is block lower triangular
with diagonal blocks $\lambda$, $B_0$ and $\lambda B_0$, so
$\det L_\phi=\lambda\det B_0\cdot\lambda^m\det B_0=\lambda^{m+1}(\det B_0)^2=\lambda^{m+1}$, as $\det B_0=
\lambda^m=\pm1$. Apply Lemma~\ref{l:fibredegree} to the identity $j$ of $N_m$, so that
$i_x^!([N_m])=[L_H]$, and to the fibre-preserving map $g$ of Lemma~\ref{l:fibrepreserving}; together with
Lemma~\ref{l:nildegree} this gives $\deg\phi=\epsilon\det L_\phi=\lambda^{m+1}$.

The identity has degree $1$ and constant maps degree $0$. If $m$ is even, the automorphism
$\nu(s,t,w)=(-s,-t,w)$ of $H_m$ commutes with every $\alpha_T$ and fixes $c_m$, so together with the
identity on the lifts it defines an automorphism of $\Gamma_m$ respecting \eqref{eq:Gammarel}. It is
frame-full with $\lambda=-1$, hence has degree $(-1)^{m+1}=-1$. If $m$ is odd, $\lambda^{m+1}=1$ in all
cases.
\end{proof}

\begin{corollary}\label{c:chiral}
For odd $m\ge3$, $N_m$ is strongly chiral and inflexible, every self-map of nonzero degree has degree
one, and the simplicial volume of $N_m$ vanishes.
\end{corollary}

\begin{proof}
The first statements are Theorem~\ref{t:selfdegree}. The vanishing of the simplicial volume follows
from Theorem~\ref{t:sourcedegree} below: $\|M_0\|\ge|d|\,\|N_m\|$ for every $d\in D(M_0,N_m)=k\ZZ$
\cite{Gromov82}, and $\|M_0\|<\infty$.
\end{proof}

\subsection{An invariant cycle in $\Lambda^{2m+1}\ff_m$}
Define
\begin{multline*}
D_m=\Big[U_1\wedge\sum_{i=1}^m B_1\wedge\cdots\wedge B_{i-1}\wedge A_i\wedge B_{i+1}\wedge\cdots\wedge B_m
\;+\;U_2\wedge B_1\wedge\cdots\wedge B_m\Big]\\
\wedge C_1\wedge\cdots\wedge C_m\in\Lambda^{2m+1}\ff_{m,\QQ}.
\end{multline*}
Let $\mathrm{top}_\fh=y\wedge x_1\wedge\cdots\wedge x_m\wedge z_1\wedge\cdots\wedge z_m$.

\begin{lemma}\label{l:cycleD}
\begin{enumerate}
\item $\partial D_m=0$.
\item $\Lambda^{2m+1}\alpha_T(D_m)=D_m$ for every $T\in\mathrm{SL}_m(\ZZ)$.
\item $C_m\wedge D_m=0$.
\item Let $L\colon\ff_m\to\fh_m$ be a Lie algebra homomorphism such that, modulo the centre $\langle
z_1,\dots,z_m\rangle$,
\[
L(U_1)\equiv\lambda y+\mu x_1,\quad L(U_2)\equiv-n(\lambda y+\mu x_1),\quad L(B_i)\equiv B_0e_i,\quad
L(A_i)\equiv nB_0e_i ,
\]
for numbers $\lambda,\mu,n$ and a matrix $B_0$, where $B_0e_i$ means $\sum_jB_{0,ji}x_j$. Then
\[
\Lambda^{2m+1}L(D_m)=(m-1)\,n\,\lambda^{m+1}(\det B_0)^2\;\mathrm{top}_\fh .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) In the boundary formula only brackets of two factors of the same monomial occur. Brackets with
the central factors vanish, the $A$'s and $B$'s commute, $[U_1,B_j]=C_j$ produces a repeated factor
$C_j$, and $[U_1,U_2]=0$. The remaining brackets are $[U_1,A_i]=R_i$ in the $i$-th term and
$[U_2,B_i]=-R_i$ in the last term. In both cases the two factors sit in positions $1$ and $i+1$, so
they contribute $(-1)^{i}R_i\wedge B_1\wedge\cdots\widehat{\ }\cdots\wedge B_m\wedge C_1\wedge\cdots\wedge
C_m$ with opposite signs (the factor $B_i$, respectively $A_i$, is removed), and cancel.

(2) The element $C_1\wedge\cdots\wedge C_m$ is multiplied by $\det T=1$, as is $B_1\wedge\cdots\wedge B_m$.
The sum $\sum_iB_1\wedge\cdots\wedge A_i\wedge\cdots\wedge B_m$ is the coefficient of $\zeta$ in
$\bigwedge_i(B_i+\zeta A_i)$, and since $\alpha_T$ acts on the families $(A_i)$ and $(B_i)$ by the same
matrix, $\bigwedge_i(B_i+\zeta A_i)$ is multiplied by $\det T=1$. Finally $\alpha_T$ fixes $U_1,U_2$.

(3) Every monomial contains $C_m$.

(4) The images $L(C_i)=[L(U_1),L(B_i)]=\lambda\sum_jB_{0,ji}z_j$ are central and
$L(C_1)\wedge\cdots\wedge L(C_m)=\lambda^m\det B_0\,z_1\wedge\cdots\wedge z_m$. Since this already involves all
central directions, central components of the images of the other factors do not contribute. For the
remaining factors, $(\lambda y+\mu x_1)\wedge B_0e_1\wedge\cdots\wedge B_0e_m=\lambda\det B_0\,y\wedge x_1\wedge
\cdots\wedge x_m$, the term with $x_1$ vanishing because $m+1$ vectors of the $m$-dimensional span of the
$x_j$ are linearly dependent. Each of the $m$ terms containing $A_i$ therefore contributes
$n\lambda\det B_0$, and the last term contributes $-n\lambda\det B_0$. The total is
$(m-1)n\lambda\det B_0\cdot\lambda^m\det B_0$.
\end{proof}

The finite check of Section~\ref{ss:checks} confirms (1)--(4) for $m=3$ by direct expansion, including
(4) for forty random choices of $\lambda,\mu,n,B_0$ and of central components.

\subsection{The rational class in $B_m$}
\begin{proposition}\label{p:classb}
There is a class $b\in H_{2m+3}(B_m;\QQ)$ such that, for every $x\in\Sigma$ and with the fibre $B_x$
identified with $L_F$ by transport along any path,
\[
i_x^!(b)=\Nom(D_m)\in H_{2m+1}(L_F;\QQ).
\]
\end{proposition}

\begin{proof}
Let $\vol_F$ be the left-invariant volume form of $L_F$ with $\int_{L_F}\vol_F=1$, and put
$\alpha=\iota_{D_m}\vol_F$, a left-invariant form of degree $(5m+2)-(2m+1)=3m+1$. By
Lemma~\ref{l:koszul} and Lemma~\ref{l:cycleD}(1), $\alpha$ is closed. It is invariant under every
$\alpha_T$ with $T\in\langle T_1,T_2\rangle$, because $\alpha_T^*\vol_F=(\det T)^5\vol_F=\vol_F$ and $D_m$ is
invariant. Finally $\iota_{C_m}\alpha=\pm\iota_{C_m\wedge D_m}\vol_F=0$ by Lemma~\ref{l:cycleD}(3).

Over $\Sigma^\circ$, the closed form $\pr_2^*\alpha$ on $\widetilde{\Sigma^\circ}\times L_F$ is invariant
under the diagonal action of $\pi_1\Sigma^\circ$ and descends to a closed form $\alpha^\circ$ on $E^\circ$.
In the flat trivialization of a collar of the boundary, $\alpha^\circ=\pr^*\alpha$. On $\partial D\times L_F$
consider $\Psi(\theta,x)=\mu_{\theta C_m}(x)$. Its derivative in the $\theta$-direction is the vector field
$C_m$, which is both left- and right-invariant because $C_m$ is central, and each $\mu_\tau$ is a left
translation and preserves $\alpha$. Hence $\Psi^*\alpha=\pr^*\alpha+d\theta\wedge\pr^*(\iota_{C_m}\alpha)=
\pr^*\alpha$, i.e.\ $\psi^*(\pr^*\alpha)=\pr^*\alpha$. Therefore $\alpha^\circ$ and the form $\pr^*\alpha$ on
$D\times L_F$ agree under the gluing and define a closed form $\bar\alpha$ on $B_m$ whose restriction to
every fibre is $\alpha$ under the flat (or product) identification.

By Lemma~\ref{l:koszul}, for every closed $\eta\in\Lambda^{2m+1}\ff^*$ we have
$\int_{L_F}\eta\wedge\alpha=\pm\eta(D_m)$ with a sign depending only on the degrees. By
Theorem~\ref{t:nomizu} the classes of such $\eta$ exhaust $H^{2m+1}(L_F;\RR)$, so by Poincar\'e duality
$[\alpha]\cap[L_F]=\pm\Nom(D_m)$, which is a rational class by Proposition~\ref{p:ratnomizu}. Hence
$[\alpha]\in H^{3m+1}(L_F;\QQ)$.

The restriction $i^*\colon H^{3m+1}(B_m;\QQ)\to H^{3m+1}(L_F;\QQ)$ is $\QQ$-linear, and its real extension
maps $[\bar\alpha]$ to the rational class $[\alpha]$. A $\QQ$-linear map whose real extension hits a
rational vector already hits it rationally, so there is $\xi\in H^{3m+1}(B_m;\QQ)$ with
$i^*\xi=\pm[\alpha]$, the sign chosen so that $i^*\xi\cap[L_F]=\Nom(D_m)$. Put $b=\xi\cap[B_m]$. Then
$i_x^!(b)=i_x^*\xi\cap[B_x]=\Nom(D_m)$, and the right side does not depend on the path because the
monodromy fixes $D_m$ and \eqref{eq:nomnatural} holds.
\end{proof}

\subsection{The source $M_0$}
By Theorem~\ref{t:thom} there are $k_0\ge1$ and a closed oriented smooth $(2m+3)$-manifold with a map
to $B_m$ carrying its fundamental class to $k_0b$. Since $2m+3\ge9\ge5$ and $B_m$ is a finite
aspherical complex, Lemma~\ref{l:surgery} gives:

\begin{definition}\label{def:M0}
Let $M_0=M_{0,m}$ be a closed connected oriented smooth $(2m+3)$-manifold with a map $j\colon M_0\to B_m$
which induces an isomorphism $\pi_1M_0\cong\Lambda_m$ and satisfies $j_*[M_0]=k_0b$. We identify
$\pi_1M_0$ with $\Lambda_m$ via $j_*$.
\end{definition}

\begin{theorem}\label{t:sourcedegree}
Put $\kappa=(m-1)k_0c_H$, with $c_H$ from \eqref{eq:cH}. Then $\kappa$ is a nonzero integer, and for every
homomorphism $\phi\colon\Lambda_m\to\Gamma_m$:
\begin{enumerate}
\item if $\phi(F)\subseteq H$ and $\phi$ is frame-full, then $\deg\phi=\kappa\,n\,\lambda^{m+1}$ with $n$
and $\lambda$ as in Theorem~\ref{t:rigidity};
\item otherwise $\deg\phi=0$.
\end{enumerate}
Every $n\in\ZZ$ occurs in (1) with $\lambda=1$. Consequently $D(M_0,N_m)=k\ZZ$ with $k=|\kappa|$.
\end{theorem}

\begin{proof}
(2) If $\deg\phi\ne0$ then by Corollary~\ref{c:nonzerodegree} $\phi(F)\subseteq H$, $\phi$ is full and
$\epsilon\ne0$, so $\phi$ is frame-full by Theorem~\ref{t:rigidity}.

(1) By Theorem~\ref{t:rigidity}, $\epsilon=1$ and the Lie algebra map $L_\phi$ of $\phi|_F$ satisfies the
hypotheses of Lemma~\ref{l:cycleD}(4), with $\det B_0=\pm1$. Let $g\colon B_m\to N_m$ be as in
Lemma~\ref{l:fibrepreserving}. Every map $M_0\to N_m$ inducing $\phi$ is homotopic to $g\circ j$. By
Lemma~\ref{l:fibredegree} (its hypotheses hold by Propositions~\ref{p:bundlegroup} and~\ref{p:classb}),
Lemma~\ref{l:fibrepreserving}, \eqref{eq:nomnatural}, Lemma~\ref{l:cycleD}(4) and \eqref{eq:cH},
\[
\deg(g\circ j)=\epsilon\,k_0\,\langle(f_{\phi|F})_*\Nom(D_m),[L_H]^*\rangle
=k_0\,(m-1)\,n\,\lambda^{m+1}\,c_H .
\]

\emph{Realization.} For $n\in\ZZ$ define $\phi_n\colon\Lambda_m\to\Gamma_m$ by
\[
U_1\mapsto Y,\quad U_2\mapsto Y^{-n},\quad B_i\mapsto X_i,\quad A_i\mapsto X_i^{\,n},\quad
C_i\mapsto c_i,\quad R_i\mapsto c_i^{\,n},\quad S_i\mapsto c_i^{-n^2},
\]
and $\tilde x\mapsto\tilde x$ for $x\in\{q,h,r,s\}$. The relations \eqref{eq:Frel} are respected:
$[Y,X_i]=c_i$, $[Y,X_i^n]=c_i^n$, $[Y^{-n},X_i]=c_i^{-n}$ and $[Y^{-n},X_i^n]=c_i^{-n^2}$, and all
other commutators of images of generators are trivial. For $T\in\GL_m(\ZZ)$ we have
$\phi_n(\alpha_T(A_i))=\prod_jX_j^{\,nT_{ji}}=\alpha_T(X_i)^n=\alpha_T(\phi_n(A_i))$, because the $X_j$ commute,
and similarly for the other indexed and central generators, while $U_1,U_2,Y$ are fixed; so $\phi_n$
intertwines the monodromy relations. It maps $C_m$ to $c_m$, so the surface relation is respected. Thus $\phi_n$ is
a homomorphism with $\phi_n(F)\subseteq H$, $\lambda=1$, $B_0=I$, and parameter $n$; it is frame-full,
so $\deg\phi_n=\kappa n$. Taking $n=1$ shows that $\kappa$ is a nonzero integer.

Since $\lambda^{m+1}=\pm1$, the degrees in (1) lie in $\kappa\ZZ$, and all of $\kappa\ZZ$ occurs.
\end{proof}

\begin{remark}\label{r:k}
The integer $k$ is not determined by our argument, since $k_0$ comes from Thom's theorem and $c_H$
from a normalization of Nomizu's isomorphism. The construction of Section~\ref{s:universal} only uses
that $k\ge1$ is fixed, and it produces sources $M$ with $D(M,N_m)=\ZZ$ in any case. Whether one can
choose $M_0$ with $\pi_1M_0\cong\Lambda_m$ and $k=1$ is a question about the integral image of
$\Omega^{SO}_{2m+3}(B_m)\to H_{2m+3}(B_m;\ZZ)$ which we do not pursue.
\end{remark}
\section{Every computably enumerable set}\label{s:universal}

Fix $m\ge3$ and let $\kappa\ne0$ and $k=|\kappa|$ be as in Theorem~\ref{t:sourcedegree}. In this section
we encode an arithmetic circuit into the fundamental group of a source.

\subsection{The circuit group}\label{ss:circuitgroup}
Let $S$ be an arithmetic circuit system (Definition~\ref{def:circuit}) in variables
$v\in\mathcal V$, with distinguished \emph{input variables}
\[
v_{\mathrm{par}},\ v_{t_1},\dots,v_{t_{k-1}}\in\mathcal V .
\]
Consider the free product
\[
\Pi=\Lambda_m*\Gamma_m^{(1)}*\cdots*\Gamma_m^{(k-1)}*\mathrm{Free}(P_v,Q_v:v\in\mathcal V),
\]
where $\Gamma_m^{(j)}$ is a copy of $\Gamma_m$. We call $\Lambda_m$ the \emph{main factor} (index $0$) and
$\Gamma_m^{(j)}$ the \emph{$j$-th copy}. Write $(u;b_1,\dots,b_m)=(U_1;B_1,\dots,B_m)$ for the frame of the
main factor and $(u^{(j)};b^{(j)}_1,\dots,b^{(j)}_m)=(Y^{(j)};X_1^{(j)},\dots,X_m^{(j)})$ for the frame of
the $j$-th copy, and $\tilde r^{(c)},\tilde s^{(c)}$ for the lifts of $r,s$ in the factor of index
$c\in\{0,\dots,k-1\}$. Put $C=[u,b_1]$ $(=C_1)$ and $E_v=[P_v,b_1]$. The \emph{circuit group} $G_S$ is the
quotient of $\Pi$ by the following finitely many relations.
\begin{enumerate}
\item[(R1)] \emph{Fibre localization.} For every $c\in\{0,\dots,k-1\}$ and every $g$ in the set of fibre
generators of all factors together with all $P_v,Q_v$:
\[
[g,\tilde r^{(c)}]=[g,\tilde s^{(c)}]=1 .
\]
\item[(R2)] \emph{Bits.} For $1\le j\le k-1$ and $1\le i,i'\le m$:
\[
[b_i,b^{(j)}_{i'}]=1,\qquad [u,u^{(j)}]=1,\qquad [u,b^{(j)}_i]=[u^{(j)},b_i]=[u^{(j)},b^{(j)}_i].
\]
\item[(R3)] \emph{Variables.} For every $v\in\mathcal V$:
\[
[Q_v,b_1]=1,\qquad [u,Q_v]=E_v .
\]
\item[(R4)] \emph{Inputs.} $E_{v_{\mathrm{par}}}=[u,A_1]$ and $E_{v_{t_j}}=[u,b^{(j)}_1]$ for $1\le j\le k-1$.
\item[(R5)] \emph{Gates.} For each equation of $S$, respectively
\[
E_{v_a}=C^{m_0},\qquad E_{v_a}=E_{v_b}E_{v_c},\qquad E_{v_a}=E_{v_b},\qquad E_{v_a}=[P_{v_b},Q_{v_c}],
\]
for the equations $v_a=m_0$, $v_a=v_b+v_c$, $v_a=v_b$, $v_a=v_bv_c$.
\end{enumerate}
For a homomorphism $\psi\colon G_S\to\Gamma_m$ let $\phi_0=\psi|_{\Lambda_m}$ and $\phi_j=\psi|_{\Gamma_m^{(j)}}$
(precomposed with the inclusions of the factors into $\Pi$ and the projection to $G_S$). By the
\emph{contribution} of a factor we mean $\deg\phi_0$, computed for the source $M_0$, respectively
$\deg\phi_j$, computed as a self-map degree of $N_m$.

\subsection{Analysis of homomorphisms}
\begin{proposition}\label{p:analysis}
Let $\psi\colon G_S\to\Gamma_m$ be a homomorphism such that some factor has nonzero contribution. Then:
\begin{enumerate}
\item every fibre generator of every factor and every $P_v,Q_v$ is mapped into $H$;
\item $\phi_0$ is frame-full with $\phi_0(F)\subseteq H$; let $\lambda,n$ be the numbers of
Theorem~\ref{t:rigidity} for $\phi_0$;
\item for each $j$ there is $t_j\in\{0,1\}$ such that $\phi_j(u^{(j)})$ and $\phi_j(b^{(j)}_i)$ have the
images $t_jL(u)$ and $t_jL(b_i)$ in $H_\ab$, and $\deg\phi_j=t_j\lambda^{m+1}$;
\item there are integers $(\eta_v)_{v\in\mathcal V}$ with $\psi(E_v)=\psi(C)^{\eta_v}$, they form a solution
of $S$, and $\eta_{v_{\mathrm{par}}}=n$ and $\eta_{v_{t_j}}=t_j$;
\item the degree of $\psi$ on $M_0\#(k-1)N_m$, i.e.\ the sum of the contributions, is
$\lambda^{m+1}\big(\kappa n+\sum_jt_j\big)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let the factor of index $c$ have nonzero contribution. By Corollary~\ref{c:nonzerodegree} (for $M_0$,
respectively $N_m$) the induced endomorphism $\sigma_c$ of $\pi$ is an automorphism. Since $r,s$ do not
commute (Lemma~\ref{l:surface}(6)), neither do $\varpi\psi(\tilde r^{(c)})=\sigma_c(r)$ and
$\varpi\psi(\tilde s^{(c)})=\sigma_c(s)$. If $g$ is one of the generators listed in (R1), then
$\varpi\psi(g)$ commutes with both, hence is trivial by Lemma~\ref{l:surface}(2), so $\psi(g)\in H$.

(2) If $c=0$, this is Corollary~\ref{c:nonzerodegree} with Theorem~\ref{t:rigidity}. If $c=j\ge1$, the same
results applied to $\phi_j$ show that $\phi_j$ is frame-full: $L(u^{(j)})=(\lambda',\mu'e_1)$ with
$\lambda'=\pm1$, and the $L(b^{(j)}_i)$ span $W$. By (1), $\psi(b_i)\in H$, and $[b_i,b^{(j)}_{i'}]=1$
for all $i'$ shows that $L(b_i)$ is orthogonal to $W$, hence horizontal. The relation
$[u^{(j)},b_i]=[u^{(j)},b^{(j)}_i]$ and Lemma~\ref{l:isotropic}(5) give $\lambda'L(b_i)=\lambda'L(b^{(j)}_i)$,
so $L(b_i)=L(b^{(j)}_i)$. Since $u$ commutes with $u^{(j)}$ and $s(L(u^{(j)}))\ne0$, $L(u)=\theta L(u^{(j)})$
for some $\theta\in\QQ$ (Lemma~\ref{l:isotropic}(1)), and $[u,b^{(j)}_i]=[u^{(j)},b^{(j)}_i]$ gives
$\theta\lambda'L(b^{(j)}_i)=\lambda'L(b^{(j)}_i)$, so $\theta=1$. Hence $L(u),L(b_1),\dots,L(b_m)$ span, and
$\phi_0(F)\subseteq H$ by (1); so $\phi_0$ is frame-full.

(3) By (2) and Theorem~\ref{t:rigidity}, $L(u)=(\lambda,\mu e_1)$ with $\lambda=\pm1$ and the $L(b_i)$ are
the columns of $B_0\in\GL_m(\ZZ)$. Fix $j$. As $u^{(j)}$ commutes with $u$, $L(u^{(j)})=t\,L(u)$ with
$t=s(L(u^{(j)}))/\lambda\in\ZZ$. As $b^{(j)}_i$ commutes with all $b_{i'}$, $L(b^{(j)}_i)$ is horizontal. The
relation $[u,b^{(j)}_i]=[u^{(j)},b_i]$ gives $\lambda L(b^{(j)}_i)=t\lambda L(b_i)$, so $L(b^{(j)}_i)=tL(b_i)$,
and $[u^{(j)},b_i]=[u^{(j)},b^{(j)}_i]$ gives $t\lambda L(b_i)=t^2\lambda L(b_i)$; since $L(b_i)\ne0$,
$t=t^2$, i.e.\ $t=t_j\in\{0,1\}$. By (1), $\phi_j(H^{(j)})\subseteq H$. If $t_j=0$, $\phi_j$ is not
frame-full and $\deg\phi_j=0$ by Theorem~\ref{t:selfdegree}. If $t_j=1$, $\phi_j$ is frame-full with the
same $\lambda$, and $\deg\phi_j=\lambda^{m+1}$ by Theorem~\ref{t:selfdegree}.

(4) The element $\psi(C)$ is central in $H$ with central coordinates $\lambda L(b_1)\ne0$, so it has
infinite order. Let $p_v$ be the $s$-coordinate of $L(P_v)$. Since $L(b_1)$ is horizontal,
$\psi(E_v)$ has central coordinates $p_vL(b_1)$, so $\psi(E_v)=\psi(C)^{\eta_v}$ with $\eta_v=p_v/\lambda\in\ZZ$.
The relation $[Q_v,b_1]=1$ makes $L(Q_v)$ horizontal, and $[u,Q_v]=E_v$ gives $\lambda L(Q_v)=p_vL(b_1)$,
i.e.\ $L(Q_v)=\eta_vL(b_1)$. Consequently $\psi([P_{v_b},Q_{v_c}])$ has central coordinates
$p_{v_b}\eta_{v_c}L(b_1)=\lambda\eta_{v_b}\eta_{v_c}L(b_1)$, that is, $\psi([P_{v_b},Q_{v_c}])=
\psi(C)^{\eta_{v_b}\eta_{v_c}}$. Since $\psi(C)$ has infinite order, each relation in (R5) becomes the
corresponding equation of $S$ for the integers $\eta_v$. For the inputs, $\psi([u,A_1])$ has central
coordinates $\lambda L(A_1)=\lambda nL(B_1)$ by Theorem~\ref{t:rigidity}(5), so $\eta_{v_{\mathrm{par}}}=n$;
and $\psi([u,b^{(j)}_1])$ has central coordinates $\lambda t_jL(b_1)$, so $\eta_{v_{t_j}}=t_j$.

(5) By Theorem~\ref{t:sourcedegree}, $\deg\phi_0=\kappa n\lambda^{m+1}$; add (3).
\end{proof}

\begin{proposition}\label{p:realize}
Let $(\eta_v)$ be an integer solution of $S$ with $\eta_{v_{\mathrm{par}}}=n$ and
$\eta_{v_{t_j}}=t_j\in\{0,1\}$. Then there is a homomorphism $\psi\colon G_S\to\Gamma_m$ which is surjective,
whose contributions are $\kappa n$ for the main factor and $t_j$ for the $j$-th copy, and which maps the
free letters into $H$.
\end{proposition}

\begin{proof}
Let $\psi$ be $\phi_n$ of Theorem~\ref{t:sourcedegree} on the main factor, the identity on the copies
with $t_j=1$, trivial on the copies with $t_j=0$, and
\[
\psi(P_v)=Y^{\eta_v},\qquad\psi(Q_v)=X_1^{\eta_v}.
\]
We check the relations. (R1): all listed generators go to $H$ or to $1$, and $\psi(\tilde r^{(c)})$,
$\psi(\tilde s^{(c)})$ are $\tilde r,\tilde s$ or $1$, which commute with $H$. (R2): for $t_j=1$ the frame
of the copy maps to $(Y;X_1,\dots,X_m)$, the image of the main frame, and $[X_i,X_{i'}]=[Y,Y]=1$ and
$[Y,X_i]=c_i$; for $t_j=0$ every term is $1$. (R3): $[X_1^{\eta_v},X_1]=1$ and $[Y,X_1^{\eta_v}]=
c_1^{\eta_v}=[Y^{\eta_v},X_1]$. (R4): $\psi(E_{v_{\mathrm{par}}})=c_1^{n}=[Y,X_1^n]=\psi([u,A_1])$, and
$\psi(E_{v_{t_j}})=c_1^{t_j}=\psi([u,b^{(j)}_1])$. (R5): $\psi(C)=c_1$, $\psi(E_v)=c_1^{\eta_v}$ and
$\psi([P_{v_b},Q_{v_c}])=c_1^{\eta_{v_b}\eta_{v_c}}$, so the gates hold because $(\eta_v)$ is a solution.

The restriction $\phi_n$ is surjective, since its image contains $Y$, all $X_i$ and $c_i$, and the four
lifts. Its contribution is $\kappa n$ by Theorem~\ref{t:sourcedegree}, and the contributions of the
copies are $1$ and $0$.
\end{proof}

\subsection{The source manifold}
\begin{definition}\label{def:MS}
Let $n_0=2m+3$ and
\[
M'_S=M_0\,\#\,\underbrace{N_m\#\cdots\#N_m}_{k-1}\,\#\,\#_{v\in\mathcal V}\big((S^1\times S^{n_0-1})\#(S^1\times
S^{n_0-1})\big),
\]
with $\pi_1M'_S=\Pi$, where the two circle summands for $v$ carry the free letters $P_v,Q_v$. Let
$B_S$ be a CW model of $K(G_S,1)$ and $f'\colon M'_S\to B_S$ a map inducing the quotient $\Pi\to G_S$. Let
$M_S$ be the manifold obtained from $M'_S$ by Lemma~\ref{l:surgery}, with $f\colon M_S\to B_S$ a
$\pi_1$-isomorphism and $f_*[M_S]=f'_*[M'_S]$.
\end{definition}

\begin{proposition}\label{p:MSdegrees}
$D(M_S,N_m)$ is the set of sums of contributions $\deg\phi_0+\sum_j\deg\phi_j$ over all homomorphisms
$\psi\colon G_S\to\Gamma_m$.
\end{proposition}

\begin{proof}
Maps $M_S\to N_m$ correspond to homomorphisms $\psi\colon G_S\to\Gamma_m$ up to conjugacy, and the map
belonging to $\psi$ is homotopic to $\hat\psi\circ f$, where $\hat\psi\colon B_S\to N_m$ induces $\psi$. Its
degree is $\langle\omega_N,\hat\psi_*f_*[M_S]\rangle=\langle\omega_N,\hat\psi_*f'_*[M'_S]\rangle$, which is the
degree of the map $M'_S\to N_m$ inducing $\psi$ composed with the quotient. By Lemma~\ref{l:connsum} this
is the sum of the degrees on the summands; the circle summands contribute $0$, since a map
$S^1\times S^{n_0-1}\to N_m$ factors up to homotopy through the projection to $S^1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}\label{ss:proofA}
Let $m\ge3$ be odd, so $\lambda^{m+1}=1$ in Proposition~\ref{p:analysis}. By Lemma~\ref{l:elementary}(1)
and Proposition~\ref{p:ce} every $D(M,N_m)$ is c.e.\ and contains $0$. Conversely let $A\subseteq\ZZ$ be
c.e.\ with $0\in A$. The relation
\[
R_A=\Big\{(n,t_1,\dots,t_{k-1})\in\ZZ^k:\ t_j\in\{0,1\},\ \kappa n+\textstyle\sum_jt_j\in A\Big\}
\]
is c.e. Let $S$ be an arithmetic circuit system for $R_A$ given by Lemma~\ref{l:circuit}, with input
variables $v_{\mathrm{par}},v_{t_1},\dots,v_{t_{k-1}}$, and let $M=M_S$. We claim $D(M,N_m)=A$.

Let $\psi\colon G_S\to\Gamma_m$. If all contributions vanish, the degree is $0\in A$. Otherwise
Proposition~\ref{p:analysis} gives integers $n$ and $t_j\in\{0,1\}$ and a solution of $S$ with these
inputs, so $(n,t)\in R_A$, and the degree is $\kappa n+\sum_jt_j\in A$. Hence $D(M,N_m)\subseteq A$ by
Proposition~\ref{p:MSdegrees}.

Conversely let $a\in A$. Division by $k$ gives $a=k n'+\varrho$ with $0\le \varrho\le k-1$; put
$n=n'\cdot\sgn(\kappa)$ so that $a=\kappa n+\varrho$, and $t_1=\dots=t_\varrho=1$, $t_{\varrho+1}=\dots=t_{k-1}=0$.
Then $(n,t)\in R_A$, so $S$ has a solution with these inputs, and Proposition~\ref{p:realize} gives
$\psi$ with degree $\kappa n+\varrho=a$. Hence $A\subseteq D(M,N_m)$. Together with
Theorem~\ref{t:selfdegree} this proves Theorem~\ref{thm:A}. \qed

\begin{corollary}\label{c:surjective}
In the situation of the proof, every element of $A$ is the degree of a map $M\to N_m$ which is
surjective on fundamental groups.
\end{corollary}

\begin{proof}
The homomorphisms of Proposition~\ref{p:realize} are surjective; this includes $a=0$, realized with
$n=0$, all $t_j=0$ and a solution of $S$ with these inputs, which exists because $0\in A$.
\end{proof}

\subsection{Examples}\label{ss:examples}
Let $m\ge3$ be odd and $N=N_m$, $M_0=M_{0,m}$, $k$ as above. The following sources need no circuit, by
Lemma~\ref{l:connsum}, Theorem~\ref{t:selfdegree}, Theorem~\ref{t:sourcedegree} and
Lemma~\ref{l:elementary}(1).

\begin{example}\label{ex:intervals}
For $a,b\ge0$,
\[
D\big(\#^aN\,\#\,\#^b(-N),\,N\big)=\{-b,-b+1,\dots,a\},
\]
\[
D\big(M_0\,\#\,\#^aN\,\#\,\#^b(-N),\,N\big)=k\ZZ+\{-b,\dots,a\}.
\]
In particular $D(M_0\#(k-1)N,N)=\ZZ$, and $D(N,N)=\{0,1\}$, $D(-N,N)=\{0,-1\}$. Thus every finite interval
containing $0$, and every union of the residue classes $0,1,\dots,a$ and $-1,\dots,-b$ modulo $k$, is a
degree set into the fixed target $N$.
\end{example}

\begin{example}[$\ZZ_{\le1}$]\label{ex:Zle1}
Since $t_j\in\{0,1\}$ is forced by the bit relations, the relation $R_{\ZZ_{\le1}}$ is described by the
single equation
\[
\kappa n+t_1+\cdots+t_{k-1}+w_1^2+w_2^2+w_3^2+w_4^2=1 ,
\]
by Lagrange's four-square theorem. An arithmetic circuit for it has the input variables, four variables
$w_i$, the constants $v_\kappa=\kappa$ and $v_1=1$, gates $v_{\kappa n}=v_\kappa v_{\mathrm{par}}$,
$v_{w_i^2}=v_{w_i}v_{w_i}$, $k+3$ addition gates accumulating the sum into a variable $v_\Sigma$, and the
equality $v_\Sigma=v_1$. The resulting source $M_S$ is obtained from
\[
M_0\,\#\,(k-1)N\,\#\,(4k+28)\,(S^1\times S^{2m+2})
\]
by surgery on the relators (R1)--(R5), and $D(M_S,N)=\ZZ_{\le1}$. Here $4k+28$ is twice the number of
circuit variables: $k$ inputs, four variables $w_i$, two constants, five products and $k+3$ partial
sums. This answers the second part of Question~\ref{q:ganz}.
\end{example}

\begin{example}\label{ex:otherdirections}
Replacing the equation of Example~\ref{ex:Zle1} by $\kappa n+\sum t_j-\sum w_i^2=1$ gives the set
$\{0\}\cup\ZZ_{\ge1}=\ZZ_{\ge0}$, an additive monoid, which was realized in \cite{CMVV26} and, as a
one-signed c.e.\ set, in \cite[Theorem~10.15]{Ganz00860}. Sets such as $\{0,1\}\cup\{-2^j:j\ge0\}$,
$\{0\}\cup\{p,-p^2:p\text{ prime}\}$ or $\{0\}\cup\{a:a\equiv1\bmod 5\}\cup\{-a:a\in\mathcal K\}$, with
$\mathcal K$ the halting set, are neither symmetric nor one-signed; they are covered by
Theorem~\ref{thm:A}.
\end{example}
\section{Symmetric universal targets}\label{s:symmetric}

A manifold $N$ admitting a self-map of degree $-1$ has only symmetric degree sets
(Lemma~\ref{l:elementary}(3)). In this section we show that this is the only restriction for two
families of targets: the manifolds $N_m$ with $m\ge4$ even, and a $7$-dimensional manifold
$N^\natural$ obtained by running the construction with $m=2$ and a single monodromy matrix.

\subsection{Even $m$}
\begin{proposition}\label{p:evenm}
Let $m\ge4$ be even. Then $N_m$ is a symmetric universal target of dimension $2m+3$.
\end{proposition}

\begin{proof}
By Theorem~\ref{t:selfdegree}, $N_m$ has a self-map of degree $-1$, so every $D(M,N_m)$ is a symmetric
c.e.\ set containing $0$ (Lemma~\ref{l:elementary} and Proposition~\ref{p:ce}). Conversely let $A$ be
symmetric and c.e.\ with $0\in A$, and let $M=M_S$ be the source constructed in
Section~\ref{ss:proofA} from the relation $R_A$. Propositions~\ref{p:analysis} and~\ref{p:MSdegrees},
which hold for every $m\ge3$, show that every degree is $0$ or of the form
$\lambda^{m+1}(\kappa n+\sum_jt_j)=\lambda(\kappa n+\sum_jt_j)$ with $\lambda=\pm1$ and $(n,t)\in R_A$; in either
case it lies in $A$ by symmetry. The realization part of Section~\ref{ss:proofA} is unchanged.
\end{proof}

Thus symmetric universal targets exist in the dimensions $2m+3=11,15,19,\dots$. Dimension $7$ is not
of this form; it requires $m=2$, where the pair $T_1,T_2$ degenerates ($J^2=0$, so $T_2=I$).

\subsection{The seven-dimensional target}\label{ss:sevendim}
Let $m=2$. Then $H_2$ is the $5$-dimensional group with generators $Y,X_1,X_2,c_1,c_2$ and
$[Y,X_i]=c_i$, and $F_2$ is the $12$-dimensional group of Section~\ref{ss:Fm}. Let
\[
T=I+J=\begin{pmatrix}1&1\\0&1\end{pmatrix}\in\SL_2(\ZZ),
\]
let $\chi^\natural\colon\pi\to\ZZ$ be the homomorphism with $\chi^\natural(q)=1$ and
$\chi^\natural(h)=\chi^\natural(r)=\chi^\natural(s)=0$, and $\rho^\natural=T^{\chi^\natural}$. Since $T$ has infinite
order, $\rho^\natural(\gamma)=I$ if and only if $\chi^\natural(\gamma)=0$.

The construction of Section~\ref{ss:construction} uses only that the monodromy representation takes
values in $\SL_m(\ZZ)$ acting through $\alpha_T$; we apply it with $\rho^\natural$ in place of $\rho$ and
define
\[
N^\natural=E(\beta_{H_2},\epsilon_0c_2),\qquad B^\natural=E(\beta_{F_2},\epsilon_0C_2),
\]
with fundamental groups $\Gamma^\natural$ and $\Lambda^\natural$. Proposition~\ref{p:bundlegroup} holds verbatim:
$N^\natural$ is a closed oriented aspherical $7$-manifold, $B^\natural$ a closed oriented aspherical
$14$-manifold, and $\Gamma^\natural$ is generated by $H_2$ and lifts $\tilde q,\tilde h,\tilde r,\tilde s$ subject
to the relations of $H_2$, $\tilde qg\tilde q^{-1}=\alpha_T(g)$, $[\tilde x,g]=1$ for $x\in\{h,r,s\}$, and
$[\tilde q,\tilde h][\tilde r,\tilde s]=c_2$; similarly for $\Lambda^\natural$. Lemma~\ref{l:conjaction} and
Lemma~\ref{l:quotient} hold with $m=2$ and $\rho^\natural$: the matrix $T$ preserves $\langle e_1\rangle$ and the
last coordinate, which is all that their proofs use.

\begin{lemma}\label{l:sevenreverse}
The map $\nu(s,t,w)=(-s,-t,w)$ on $H_2$, extended by the identity on the lifts, is an automorphism of
$\Gamma^\natural$. It is induced by an orientation-reversing diffeomorphism of $N^\natural$. In particular
$-1\in D(N^\natural,N^\natural)$, and every degree set $D(M,N^\natural)$ is symmetric.
\end{lemma}

\begin{proof}
The map $\nu$ preserves $\beta(s,t')=st'$, so it is an automorphism of $H_2$ and of the Lie group;
it commutes with $\alpha_T$ and fixes the centre pointwise. Hence it preserves all relations of
$\Gamma^\natural$. On the fibre it multiplies the volume form by $(-1)^3=-1$. The induced diffeomorphism of
$L_{H_2}$ commutes with the flat monodromy and with the central clutching, so it defines a
fibre-preserving diffeomorphism of $N^\natural$ covering the identity of $\Sigma$, reversing the fibre
orientation and hence the orientation of $N^\natural$.
\end{proof}

\subsection{Rigidity for $N^\natural$}
Let $G\in\{\Gamma^\natural,\Lambda^\natural\}$ with fibre $K\in\{H_2,F_2\}$ and frame $(u;b_1,b_2)$, and let
$\phi\colon G\to\Gamma^\natural$ with $\phi(K)\subseteq H_2$, base map $\sigma$ of degree $\epsilon$ and linear map
$L$, as in Section~\ref{s:rigidity}.

\begin{theorem}\label{t:sevenrigidity}
Assume that $\phi$ is full. The following are equivalent: (i) $\epsilon\ne0$; (ii) $\phi$ is
frame-full. If they hold, then $\sigma$ is an automorphism, $\chi^\natural\circ\sigma=a\chi^\natural$ with
$a=\pm1$, $L(u)=(\lambda,\mu e_1)$, the $L(b_i)$ are horizontal with matrix
\[
B_0=\begin{pmatrix}a v&w\\0&v\end{pmatrix},
\]
and $\lambda,v\in\{1,-1\}$ with $\lambda v=\epsilon$. For $G=\Lambda^\natural$ moreover $L(U_2)=-nL(U_1)$ and
$L(A_i)=nL(B_i)$ for an integer $n$.
\end{theorem}

\begin{proof}
The intertwining relation of Lemma~\ref{l:intertwine} holds with $\rho^\natural$. For $x\in\{h,r,s\}$,
$\rho^\natural(x)=I$, so $\rho^\natural(\sigma(x))$ acts trivially on the image of $L$, which is everything;
hence $\chi^\natural(\sigma(x))=0$ and $\chi^\natural\circ\sigma=a\chi^\natural$ with $a=\chi^\natural(\sigma(q))$.

Assume (i). By Lemma~\ref{l:surface}(5), $\sigma$ is an automorphism; $\chi^\natural\circ\sigma$ is then onto
$\ZZ$, so $a=\pm1$. The vectors of $(H_2)^\QQ_\ab$ fixed by $T$ form the plane $P=\{(s,\mu e_1)\}$, and
the proof of Lemma~\ref{l:basedegnonzero} applies verbatim: the unindexed letters map into $P$, the
indexed letters span $W$, and some unindexed letter has image outside $W$. The proof of
Lemma~\ref{l:surfacerel} applies verbatim too (it used only $m\ge2$, the fixed plane $P$,
Lemma~\ref{l:quotient} and Lemma~\ref{l:centralext}), so the second central coordinate of $\phi(d_2)$ is
$\epsilon$. Writing $L(u)=(\lambda,\mu e_1)$ and $v$ for the second coordinate of $L(b_2)$, this gives
$\lambda v=\epsilon$, so $\lambda,v\in\{\pm1\}$.

The relation $\tilde qb_2\tilde q^{-1}=\alpha_T(b_2)=b_1b_2$ in $G$ gives, after applying $\phi$ and passing to
$H_\ab$, $L(b_1)+L(b_2)=T^aL(b_2)$, so $L(b_1)=(T^a-I)L(b_2)=aJL(b_2)=(av,0)^{\mathsf T}$. Writing
$L(b_2)=(w,v)^{\mathsf T}$ gives the displayed $B_0$, which is invertible; so (i) implies (ii).

Conversely assume (ii). The $L(b_i)$ commute and span $W$ together with $L(u)\notin W$
(Lemma~\ref{l:isotropic}(2)), so they are horizontal and $\lambda\ne0$. The argument of
Lemma~\ref{l:surfacerel} applies with $u^*=u$: for $x\in\{q,h,r,s\}$ the lift $\tilde x$ commutes with $u$,
and the rest of the proof uses only the existence of $u^*$ and Lemma~\ref{l:centralext}, which is valid
for every degree. Hence $\lambda v=\epsilon$, where $v\ne0$ because $B_0$ is invertible and its second row is
$(0,v)$ by the computation above. Thus $\epsilon\ne0$.

The statements about $U_2$ and $A_i$ are proved exactly as in the proof of Theorem~\ref{t:rigidity}.
\end{proof}

\begin{remark}
Unlike Theorem~\ref{t:rigidity}, Theorem~\ref{t:sevenrigidity} does not exclude $\epsilon=-1$, and we
do not need to decide whether base maps of degree $-1$ actually occur: in the symmetric case every
sign is harmless. This is why a single unipotent monodromy matrix suffices in dimension $7$, whereas
the sign detection of Theorem~\ref{t:rigidity} needs two commuting matrices and a Jordan block of size
at least three.
\end{remark}

\begin{proposition}\label{p:sevendegrees}
\begin{enumerate}
\item A homomorphism $\phi\colon\Gamma^\natural\to\Gamma^\natural$ has nonzero degree if and only if $\phi(H_2)\subseteq
H_2$ and $\phi$ is frame-full, and then $\deg\phi=\epsilon\lambda=v$. Hence $D(N^\natural,N^\natural)=\{-1,0,1\}$.
\item There are a closed connected oriented smooth $7$-manifold $M^\natural_0$ with $\pi_1M^\natural_0\cong
\Lambda^\natural$ and a nonzero integer $\kappa^\natural$ such that every homomorphism $\Lambda^\natural\to\Gamma^\natural$ has
degree $\kappa^\natural\epsilon\lambda n$ if it is frame-full with $\phi(F_2)\subseteq H_2$, and $0$ otherwise.
Every $n$ occurs with $\epsilon=\lambda=1$, so $D(M^\natural_0,N^\natural)=k^\natural\ZZ$ with
$k^\natural=|\kappa^\natural|$.
\end{enumerate}
\end{proposition}

\begin{proof}
Corollary~\ref{c:nonzerodegree} holds for $N^\natural$ with the same proof. (1) The Lie algebra map has
block triangular matrix with diagonal blocks $\lambda$, $B_0$, $\lambda B_0$, so its determinant is
$\lambda^3(\det B_0)^2=\lambda(av^2)^2=\lambda$; by Lemmas~\ref{l:fibrepreserving},~\ref{l:fibredegree}
and~\ref{l:nildegree}, $\deg\phi=\epsilon\lambda=\lambda^2v=v$. The identity, the constant map and the
automorphism $\nu$ of Lemma~\ref{l:sevenreverse} realize $1,0,-1$.

(2) Lemma~\ref{l:cycleD} holds for $m=2$: the proofs of (1), (3), (4) do not use $m\ge3$, and (2)
only uses $\det T=1$. Hence Proposition~\ref{p:classb} gives a class $b^\natural\in H_7(B^\natural;\QQ)$ with
fibre intersection $\Nom(D_2)$, and Thom's theorem and Lemma~\ref{l:surgery} give $M^\natural_0$ with
$j_*[M^\natural_0]=k_0^\natural b^\natural$. For a frame-full $\phi$, Lemma~\ref{l:cycleD}(4) with $m=2$ gives
$(m-1)n\lambda^{3}(\det B_0)^2=n\lambda$, and the degree is $\epsilon k^\natural_0c_{H_2}n\lambda$. Put
$\kappa^\natural=k^\natural_0c_{H_2}$. The homomorphisms $\phi_n$ of Theorem~\ref{t:sourcedegree} with $m=2$ respect
the relations of $\Lambda^\natural$ and $\Gamma^\natural$ and have $\epsilon=\lambda=1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}}
The even case is Proposition~\ref{p:evenm}. For $N^\natural$, every $D(M,N^\natural)$ is a symmetric c.e.\
set containing $0$ by Lemma~\ref{l:sevenreverse} and Proposition~\ref{p:ce}. Let $A$ be symmetric
c.e.\ with $0\in A$. Build the circuit group $G^\natural_S$ exactly as in Section~\ref{ss:circuitgroup},
with $\Lambda^\natural$ as main factor, $k^\natural-1$ copies of $\Gamma^\natural$, and $m=2$ in the bit relations
(R2). Let $\psi\colon G^\natural_S\to\Gamma^\natural$ be a homomorphism with some nonzero contribution. The proof of
Proposition~\ref{p:analysis} goes through with Theorem~\ref{t:sevenrigidity} in place of
Theorem~\ref{t:rigidity}, with one addition in part (3): if $t_j=1$ the $j$-th copy has the same
$\lambda$, and the same $v$ since $L(b^{(j)}_2)=L(b_2)$, hence by $\lambda_jv_j=\epsilon_j$ the same
$\epsilon$; its contribution is $\epsilon\lambda$. The total degree is therefore
\[
\epsilon\lambda\Big(\kappa^\natural n+\sum_jt_j\Big)\in\pm A=A .
\]
The realization of every $a\in A$ is as in Section~\ref{ss:proofA}, using Proposition~\ref{p:realize},
whose proof does not use $m\ge3$. Hence $D(M^\natural_S,N^\natural)=A$. \qed

\begin{remark}\label{r:dim8}
In \cite[Theorem~10.15]{Ganz00860} symmetric c.e.\ sets were realized as degree sets $D(M,N)$ of
pairs of $8$-manifolds, the target $N$ depending on the set (it is a principal $T^2$-bundle over $P\times T^3$, where the hyperbolic
$3$-manifold $P$ must have volume larger than a bound depending on the source, which in turn is a
Sullivan realization of a cup form encoding a Diophantine definition of the set). Theorem~\ref{thm:B} realizes all of them in dimension $7$
with one target. The question whether symmetric c.e.\ sets occur below dimension $7$ is discussed in
Section~\ref{s:open}.
\end{remark}
\section{Dimensions and necessary conditions}\label{s:dimensions}

In this section we prove Theorem~\ref{thm:C}. Part~(1) combines the targets of
Theorems~\ref{thm:A} and~\ref{thm:B} with a product theorem of Neofytidis, Sun, Tian, Wang and Wang;
parts~(2) and~(3) are obstructions.

\subsection{Products with hyperbolic manifolds}
\begin{theorem}[{Neofytidis--Sun--Tian--Wang--Wang \cite[Theorem~3.4]{NSTWW24}}]\label{t:nstww}
Let $M,N$ be closed oriented $n$-manifolds and $W$ a closed oriented $k$-manifold such that
\begin{enumerate}
\item[(i)] $W$ admits no map of nonzero degree from a product $W_1\times W_2$ of closed oriented
manifolds of positive dimensions;
\item[(ii)] for every map $M\to W$ the induced map $H_k(M;\QQ)\to H_k(W;\QQ)$ is zero;
\item[(iii)] $D(W,W)=\{0,1\}$.
\end{enumerate}
Then $D(M\times W,N\times W)=D(M,N)$.
\end{theorem}

Theorem~\ref{t:nstww} is a special case of results of Neofytidis and of Neofytidis, Wang and Wang
on degrees of maps into products \cite[Theorem~1.4]{Neofytidis17}, \cite[Theorem~4.6]{NWW23}. For
$k>n$ condition~(ii) is empty, since $H_k(M;\QQ)=0$ \cite[Remark~3.7]{NSTWW24}.

\begin{lemma}\label{l:hyperbolicW}
For every $k\ge3$ there is a closed oriented hyperbolic $k$-manifold $W$ with $D(W,W)=\{0,1\}$, and
every closed oriented hyperbolic manifold satisfies condition~(i).
\end{lemma}

\begin{proof}
By Belolipetsky and Lubotzky \cite[Theorem~1.1]{BL05}, for every $k\ge2$ and every finite group $G$
there is a compact hyperbolic $k$-manifold $W$ with $\Isom(W)\cong G$; the manifolds produced there are
quotients by torsion-free lattices in the identity component of $\Isom(\HH^k)$, hence orientable
(compare \cite[Lemma~3.5]{NSTWW24}, where these manifolds are used as closed oriented manifolds, and
\cite[Lemma~10.17]{Ganz00860}). Take $G$ of odd order, for instance trivial. For $k\ge3$ every self-map of
nonzero degree has degree $\pm1$ because the simplicial volume of $W$ is positive
\cite{Gromov82,Thurston}, hence is a homotopy equivalence (Lemma~\ref{l:finiteindex} and the
Hopf property of $\pi_1W$) and is homotopic to an isometry by Mostow rigidity \cite{Mostow68}. An
orientation-reversing isometry has even order in $\Isom(W)$, because its square preserves
orientation; so no self-map has degree $-1$ when $|\Isom(W)|$ is odd \cite[Lemma~3.5]{NSTWW24}.
Condition~(i) for hyperbolic manifolds is a theorem of Kotschick and L\"oh \cite{KL09}.
\end{proof}

\begin{proposition}\label{p:products}
Let $N$ be a universal target of dimension $n$, and let $W$ be a closed oriented hyperbolic manifold
of dimension $k>n$ with $D(W,W)=\{0,1\}$. Then $N\times W$ is a universal target. The same holds with
``symmetric universal'' in place of ``universal''.
\end{proposition}

\begin{proof}
Every degree set into $N\times W$ is c.e.\ and contains $0$ (Proposition~\ref{p:ce}). Let $A$ be c.e.\
with $0\in A$, and choose $M$ with $D(M,N)=A$. By Theorem~\ref{t:nstww} and Lemma~\ref{l:hyperbolicW},
$D(M\times W,N\times W)=A$. In the symmetric case $N$ has a self-map $\nu$ of degree $-1$, and $\nu\times\id_W$
has degree $-1$, so every degree set into $N\times W$ is symmetric (Lemma~\ref{l:elementary}(3)).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(1)]
By Theorem~\ref{thm:A}, $N_m$ is a universal target of dimension $2m+3$ for odd $m\ge3$, giving
dimensions $9,13,17,21,\dots$. By Proposition~\ref{p:products} with $N=N_3$ and $k\ge10$ we get every
dimension $9+k\ge19$. By Theorem~\ref{thm:B} symmetric universal targets exist in dimension $7$ and in
the dimensions $2m+3$ with $m\ge4$ even, that is $11,15,19,\dots$; Proposition~\ref{p:products} with
$N=N^\natural$ and $k\ge8$ gives every dimension $7+k\ge15$.
\end{proof}

\begin{remark}\label{r:missingdims}
The method leaves open universal targets in dimensions $1\le n\le8$ and $n\in\{10,11,12,14,15,16,18\}$,
and symmetric universal targets in dimensions $3\le n\le6$ and $n\in\{8,9,10,12,13,14\}$; dimensions
$1$ and $2$ are excluded by Theorem~\ref{thm:C}(3) below. Products with hyperbolic manifolds of
dimension $k\le n$ need condition~(ii) of Theorem~\ref{t:nstww} for every source, which the volume
argument of \cite[Lemma~3.6]{NSTWW24} provides only for one source at a time. It would be enough to
know that for a fixed universal target $N$ the sources may be chosen with $H_k$ generated by classes
of bounded simplicial norm; we do not know whether this is the case.
\end{remark}

\subsection{Necessary conditions}
Recall from \cite{Gromov82} and \cite[Section~2]{CL15} that a \emph{functorial semi-norm} in degree $d$
assigns to every topological space $X$ a semi-norm $|\cdot|$ on $H_d(X;\RR)$ with
$|f_*\alpha|\le|\alpha|$ for all continuous maps $f$; the values $\infty$ are allowed. The simplicial volume
$\|X\|=\|[X]\|_1$ of a closed oriented manifold is the value of the $\ell^1$-semi-norm on the real
fundamental class \cite{Gromov82}.

\begin{proposition}\label{p:necessary}
Let $N$ be a closed connected oriented $n$-manifold.
\begin{enumerate}
\item If $N$ is a universal target, then $D(N,N)=\{0,1\}$. If $N$ is a symmetric universal target,
then $D(N,N)=\{-1,0,1\}$. In both cases $N$ is inflexible in the sense of Crowley and L\"oh
\cite[Definition~1.4]{CL15}.
\item If there is a closed oriented $n$-manifold $M$ with $D(M,N)$ infinite, then every functorial
semi-norm in degree $n$ that is finite on $[M]$ vanishes on $[N]$; in particular $\|N\|=0$, and $N$
is not strongly inflexible \cite[Definition~6.14]{CL15}.
\item Universal and symmetric universal targets satisfy the hypothesis of (2) with $D(M,N)=\ZZ$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $N$ be universal. The set $\{0,1\}$ is c.e., so $\{0,1\}=D(M,N)$ for some $M$. If $d\in D(N,N)$,
then $d\cdot D(M,N)\subseteq D(M,N)$ by Lemma~\ref{l:elementary}(2), so $d\in\{0,1\}$; and $0,1\in D(N,N)$.
In the symmetric case use the symmetric set $\{-1,0,1\}$ instead, and note that $D(N,N)$ is itself
a degree set into $N$, hence symmetric, and contains $1$.

(2) If $f\colon M\to N$ has degree $d$, then $|d|\,|[N]|=|f_*[M]|\le|[M]|<\infty$; letting $|d|\to\infty$ gives
$|[N]|=0$. The simplicial volume is finite on every closed manifold. The last statement is the
definition of strong inflexibility.

(3) $\ZZ$ is c.e.\ and symmetric.
\end{proof}

\begin{remark}\label{r:inflexiblenotstrong}
By Proposition~\ref{p:necessary}, the manifolds $N_m$ ($m\ge3$ odd) and every universal target are
inflexible but not strongly inflexible, and in fact satisfy the strongest possible failure of strong
inflexibility. They are aspherical, so they say nothing about Gromov's question on simply connected
spaces \cite[Question~1.1]{CL15}. In the opposite direction, every closed hyperbolic manifold is
strongly inflexible \cite[Example~6.15]{CL15} and hence never a universal target.
\end{remark}

\begin{corollary}\label{c:notuniversal}
The following closed manifolds are not universal targets and not symmetric universal targets:
spheres, tori and more generally manifolds with a self-map of degree $d\notin\{-1,0,1\}$; manifolds of
positive simplicial volume, in particular hyperbolic manifolds and manifolds with a nonzero degree
map onto a hyperbolic manifold of the same dimension; strongly inflexible manifolds; and the
$2$-step nilmanifolds $L(\beta)$ of Section~\ref{ss:bilinear}, in particular the fibres $L_H$ of our
bundles.
\end{corollary}

\begin{proof}
All are immediate from Proposition~\ref{p:necessary}(1),(2), except the last class. On $G(\beta)$ the
map $\delta_j(u,v,w)=(ju,jv,j^2w)$ is an endomorphism for every $j\in\ZZ$, because $\beta(ju,jv')=j^2\beta(u,v')$.
Its Lie algebra map is diagonal with determinant $j^{a}$, where $a$ is the dimension of $L(\beta)$ plus
the dimension of the central coordinate space, so $j^a\in D(L(\beta),L(\beta))$ by
Lemma~\ref{l:nildegree}.
\end{proof}

\subsection{Low dimensions}
\begin{proposition}\label{p:lowdim}
\begin{enumerate}
\item There are no universal or symmetric universal targets of dimension $1$ or $2$.
\item If $N$ is a universal or symmetric universal target of dimension $3$, then $N$ is not prime, and
every prime summand $R$ of $N$ has infinite self-degree set $D(R,R)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The only closed connected $1$-manifold is $S^1$, and $D(S^1,S^1)=\ZZ$, contradicting
Proposition~\ref{p:necessary}(1). Every closed oriented surface $\Sigma_g$ admits an
orientation-reversing diffeomorphism, so all degree sets into it are symmetric and it is not a
universal target. It is not a symmetric universal target either: for $g=0$ and $g=1$ it has self-maps
of degree $2$, and for $g\ge2$ the symmetric c.e.\ set $\{-2,0,2\}$ is not a degree set into
$\Sigma_g$. Indeed, $D(M,\Sigma_g)$ for $\dim M=2$ means $M=\Sigma_h$, and if $\Sigma_h\to\Sigma_g$ has degree
$2$, then $h\ge g$ by Kneser's inequality $|\deg f|(g-1)\le h-1$ \cite{Kneser30}, so the pinch map
$\Sigma_h=\Sigma_g\#\Sigma_{h-g}\to\Sigma_g$ has degree $1$.

(2) Let $N$ be a universal or symmetric universal $3$-manifold. Since $\ZZ$ is a degree set into $N$,
there is $M$ with $|D(M,N)|=\infty$. By Derbez, Sun and Wang \cite[Theorem~1.2]{DSW10} every prime
factor $R$ of $N$ has $|D(R,R)|=\infty$. If $N$ were prime, $D(N,N)$ would be infinite, contradicting
Proposition~\ref{p:necessary}(1).
\end{proof}

Proposition~\ref{p:lowdim}(2) combined with the theory of self-degrees of prime $3$-manifolds
\cite{SWWZ12,DSW10} restricts the prime summands of a $3$-dimensional universal target to manifolds
with infinite self-degree sets, which are determined for large classes of prime $3$-manifolds in
\cite{SWWZ12}; for instance hyperbolic summands are excluded. We do not know whether such a connected sum can be universal; see
Section~\ref{s:open}. Peng \cite{Peng03117} showed that the degree sets of maps from closed
$3$-manifolds into a fixed Heisenberg $3$-manifold are exactly the c.e.\ sets containing $0$ that are
closed under multiplication by squares; in particular the Heisenberg manifolds are not universal
targets, in accordance with Proposition~\ref{p:necessary}(1), since they have self-maps of degree
$j^2$ for every $j$.

\subsection{Summary table}
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lll}
\hline
dimension $n$ & universal target & symmetric universal target\\
\hline
$1,2$ & no & no\\
$3$ & open; not prime & open; not prime\\
$4,5,6$ & open & open\\
$7$ & open & yes, $N^\natural$\\
$8$ & open & open\\
$9$ & yes, $N_3$ & open\\
$10$ & open & open\\
$11$ & open & yes, $N_4$\\
$12$ & open & open\\
$13$ & yes, $N_5$ & open\\
$14$ & open & open\\
$15,16$ & open & yes\\
$17$ & yes, $N_7$ & yes\\
$18$ & open & yes\\
$\ge19$ & yes & yes\\
\hline
\end{tabular}
\end{center}
\section{Uniformity and complexity}\label{s:complexity}

In this section we prove Theorem~\ref{thm:E}. Let $m=3$, $N=N_3$, $\Gamma=\Gamma_3$, and let $k$, $\kappa$ and
$M_0$ be as in Theorem~\ref{t:sourcedegree}; they are fixed once and for all.

\subsection{Inputs}
A closed oriented PL manifold is given by a finite oriented simplicial complex. Every closed smooth
manifold has a smooth triangulation, unique up to PL homeomorphism \cite{Whitehead40}, and for the
manifolds of this paper we fix such triangulations. Degree sets depend only on the oriented homotopy
type (Lemma~\ref{l:elementary}(4)), so we may speak of $D(M,N)$ for a triangulated $M$.

Recognizing whether a finite complex of dimension $9$ is a PL manifold is not a decidable problem,
since PL recognition of the $5$-sphere is undecidable by a theorem of Novikov
\cite{VKF74}; this is why the problems below are formulated as promise
problems. A set $\mathcal P$ of codes of closed oriented $9$-manifolds is \emph{in the class
$\Sigma^0_k$ (or $\Pi^0_k$) on manifolds} if there is a $\Sigma^0_k$ (or $\Pi^0_k$) set of finite
complexes whose intersection with the codes of closed oriented $9$-manifolds is $\mathcal P$. It is
\emph{complete} if moreover every $\Sigma^0_k$ (or $\Pi^0_k$) subset of $\NN$ many-one reduces to it by
a computable map whose values are codes of closed oriented $9$-manifolds.

\begin{lemma}\label{l:uniformce}
There is a computable function which, given a finite complex $M$ (or a pair $M,M'$) and $s\in\NN$,
outputs a finite set $D_s(M)\subseteq\ZZ$, increasing in $s$, such that $\bigcup_sD_s(M)=D(M,N)$ whenever $M$
is a closed oriented $9$-manifold.
\end{lemma}

\begin{proof}
This is the uniform version of Proposition~\ref{p:ce}. Enumerate the iterated barycentric
subdivisions $M^{(s)}$ of $M$ and all simplicial maps from $M^{(s)}$ to the fixed triangulation of $N$,
and compute their degrees as simplicial chain maps on the fundamental cycle. By simplicial
approximation every continuous map is homotopic to one of these \cite[Theorem~2C.1]{Hatcher}.
\end{proof}

\subsection{The computable sequence}
\begin{proposition}\label{p:uniformsource}
There is a computable function $e\mapsto M_e$ assigning to every $e\in\NN$ a triangulated closed
connected oriented smooth $9$-manifold with $D(M_e,N)=W_e\cup\{0\}$.
\end{proposition}

\begin{proof}
Each step of the proof of Theorem~\ref{thm:A} in Section~\ref{ss:proofA} is effective in $e$.

\emph{The circuit.} The relation $R_{W_e\cup\{0\}}$ is c.e.\ uniformly in $e$, so by the uniform form of
the MRDP theorem (Theorem~\ref{t:mrdp}; the proofs in \cite{Davis73,Matiyasevich93} produce the
polynomial computably from an enumeration index) and Lemma~\ref{l:circuit}, an arithmetic circuit
system $S_e$ for it is computable from $e$.

\emph{The group.} The presentation of $G_{S_e}$ consists of a fixed finite presentation of
$\Lambda_3*\Gamma_3^{*(k-1)}$, the free letters, and the relators (R1)--(R5), all computable from $S_e$.

\emph{The manifold.} The connected sum $M'_{S_e}$ of the fixed triangulated manifolds $M_0$ and
$N$ and of the required number of copies of $S^1\times S^8$ has a triangulation computable from $e$.
The relators are words in the generators; represent them by simplicial loops, computably, using
fixed simplicial loops for the generators of each summand. In dimension $9$, after subdivision,
these loops can be moved by an explicit general position procedure to disjoint PL embedded circles,
and they have trivial normal bundles because $M'_{S_e}$ is orientable. Surgery on these circles, with
either framing, gives a triangulated manifold $M_e$; everything is computable. By van Kampen,
$\pi_1M_e=G_{S_e}$, because the meridian spheres of the surgeries are simply connected
($9-2\ge 2$), and the map to $B_{S_e}$ extends over the trace of the surgery since the relators are
trivial in $G_{S_e}$. This is the construction of Lemma~\ref{l:surgery}, and the proof of
Theorem~\ref{thm:A} applies: $D(M_e,N)=W_e\cup\{0\}$. The smoothing of $M_e$ is the one induced by the
smooth surgery on smooth representatives, which we do not need to compute.
\end{proof}

\subsection{Index sets}
We use the following standard completeness results for index sets of c.e.\ sets $W_e\subseteq\NN$
\cite[Chapter~IV, Sections~3 and~4]{Soare87}, \cite[Chapter~14]{Rogers67}:
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lll}
\hline
index set & description & completeness\\
\hline
$\{e:n\in W_e\}$ ($n$ fixed) & membership & $\Sigma^0_1$\\
$\mathrm{Emp}=\{e:W_e=\emptyset\}$ & emptiness & $\Pi^0_1$\\
$\mathrm{Fin}=\{e:W_e\text{ finite}\}$ & finiteness & $\Sigma^0_2$\\
$\mathrm{Tot}=\{e:W_e=\NN\}$ & totality & $\Pi^0_2$\\
$\mathrm{Cof}=\{e:W_e\text{ cofinite}\}$ & cofiniteness & $\Sigma^0_3$\\
$\mathrm{Rec}=\{e:W_e\text{ decidable}\}$ & decidability & $\Sigma^0_3$\\
$\{(e,e'):W_e=W_{e'}\}$ & equality & $\Pi^0_2$\\
\hline
\end{tabular}
\end{center}
For membership, completeness follows from the $s$-$m$-$n$ theorem applied to the halting set; for the
equality relation, $\mathrm{Tot}$ reduces to it by $e\mapsto(e,e_\NN)$, with $e_\NN$ an index of $\NN$.

Fix the computable bijection $\zeta\colon\NN\to\ZZ\setminus\{0\}$, $\zeta(2x)=x+1$, $\zeta(2x+1)=-x-1$. For a c.e.\
set $X\subseteq\NN$ put $\hat X=\{0\}\cup\zeta(X)\subseteq\ZZ$; an index for $\hat X$ is computable from an index
for $X$. Then $\hat X=\{0\}$ iff $X=\emptyset$, $\hat X$ is finite (cofinite, decidable) iff $X$ is,
$\hat X=\ZZ$ iff $X=\NN$, $\hat X=\hat X'$ iff $X=X'$, and $d\in\hat X$ iff $\zeta^{-1}(d)\in X$ for $d\ne0$.

\begin{proof}[Proof of Theorem~\ref{thm:E}]
The sequence $M_e$ is given by Proposition~\ref{p:uniformsource}.

\emph{Upper bounds.} By Lemma~\ref{l:uniformce}, $D(M,N)$ is a c.e.\ subset of $\ZZ$ uniformly in a
code of $M$. Hence on manifolds ``$d\in D(M,N)$'' is $\Sigma^0_1$, ``$D(M,N)=\{0\}$'' is $\Pi^0_1$,
``$D(M,N)$ is finite'' is $\Sigma^0_2$, ``$D(M,N)=\ZZ$'' is $\Pi^0_2$, ``cofinite'' and ``decidable''
are $\Sigma^0_3$, and equality of two degree sets is $\Pi^0_2$, by the same quantifier computations as
for the corresponding index sets \cite[Chapter~IV]{Soare87}.

\emph{Lower bounds.} Let $\mathcal I$ be one of the index sets of the table and $\mathcal P$ the
corresponding property of degree sets. The computable map $e\mapsto M_{\hat e}$, where $\hat e$ is an
index of $\widehat{W_e}$, satisfies $D(M_{\hat e},N)=\widehat{W_e}$, so $e\in\mathcal I$ iff
$D(M_{\hat e},N)$ has $\mathcal P$. For membership of a fixed $d\ne0$ use the index set
$\{e:\zeta^{-1}(d)\in W_e\}$. This proves (1)--(3); in particular $d=1$ gives the undecidability of the
existence of a degree-one map onto $N$.

\emph{Tori.} This is Proposition~\ref{p:torus} below.
\end{proof}

\begin{remark}\label{r:turingdegrees}
By Proposition~\ref{p:uniformsource}, the degree sets $D(M,N)$ realize every c.e.\ Turing degree,
and for every c.e.\ set $X$ the problem ``$d\in D(M_X,N)$'' has the same Turing degree as $X$. The
same arguments apply verbatim to $N_m$ for odd $m\ge3$, to the symmetric universal targets (with
symmetric sets $X\cup-X$), and to the products of Proposition~\ref{p:products}.
\end{remark}

\subsection{Tori}
\begin{lemma}[content lemma]\label{l:content}
Let $\mu\colon(\ZZ^b)^n\to\ZZ^r$ be multilinear, and let $c(\mu)$ be the greatest common divisor of all
coordinates of all values of $\mu$ (with $c(\mu)=0$ if $\mu=0$). Then there is $x\in(\ZZ^b)^n$ such that the
greatest common divisor of the coordinates of $\mu(x)$ is $c(\mu)$. If $r=1$, the set of values of $\mu$ is
$c(\mu)\ZZ$.
\end{lemma}

\begin{proof}
Induction on $n$; for $n=0$, $\mu$ is a constant vector. Let $n\ge1$ and write $\mu(x_1,\dots,x_n)=
A(x_2,\dots,x_n)\,x_1$, where $A(x_2,\dots,x_n)$ is an $r\times b$ integral matrix depending multilinearly on
$x_2,\dots,x_n$. For a fixed integral matrix $A$ with gcd of entries $g$, the Smith normal form
$A=U\diag(g,g_2,\dots)V$ with $U,V$ unimodular \cite[Chapter~II]{Newman72} shows that $x_1=V^{-1}e_1$
gives $Ax_1=gUe_1$, whose coordinates have gcd $g$ because $Ue_1$ is primitive; and no $x_1$ gives a
smaller gcd. Apply the induction hypothesis to the multilinear map $(x_2,\dots,x_n)\mapsto
A(x_2,\dots,x_n)\in\ZZ^{rb}$, whose content is $c(\mu)$ because the entries of $A(x_2,\dots,x_n)$ are the
values $\mu(e_i,x_2,\dots,x_n)$ and their coordinates. This gives $(x_2,\dots,x_n)$ with gcd of entries
$c(\mu)$, and then $x_1$ as above.

For $r=1$, fix $(x_2,\dots,x_n)$ such that the row vector $A(x_2,\dots,x_n)$ has content $c(\mu)$; then
$x_1\mapsto A x_1$ has image $c(\mu)\ZZ$. All values lie in $c(\mu)\ZZ$ by definition.
\end{proof}

\begin{proposition}\label{p:torus}
Let $M$ be a closed connected oriented $n$-manifold and $b=b_1(M)$. Then
\[
D(M,T^n)=c\ZZ,\qquad c=\gcd\big\{\langle x_{i_1}\cup\cdots\cup x_{i_n},[M]\rangle:1\le i_1,\dots,i_n\le b\big\},
\]
where $x_1,\dots,x_b$ is a basis of $H^1(M;\ZZ)$. The integer $c$ is computable from a triangulation of
$M$. Consequently all the problems of Theorem~\ref{thm:E}(1)--(3) with $T^n$ in place of $N$ are
decidable on manifolds.
\end{proposition}

\begin{proof}
Since $T^n=K(\ZZ^n,1)$, homotopy classes of maps $M\to T^n$ correspond to $n$-tuples $(y_1,\dots,y_n)\in
H^1(M;\ZZ)^n$, via $y_i=f^*\theta_i$ for the standard generators $\theta_i$ of $H^1(T^n;\ZZ)$. As
$\langle\theta_1\cup\cdots\cup\theta_n,[T^n]\rangle=1$, the degree is $\langle y_1\cup\cdots\cup y_n,[M]\rangle$, which
is a multilinear function of $(y_1,\dots,y_n)\in(\ZZ^b)^n$ ($H^1(M;\ZZ)$ is free). Lemma~\ref{l:content}
with $r=1$ gives $D(M,T^n)=c\ZZ$, and $c$ is the gcd of the values on basis vectors by
multilinearity. Simplicial cohomology and cup products are computable from a triangulation. Given
$c$, membership, finiteness ($c=0$), totality ($c=1$), cofiniteness and decidability (always) and
equality ($c=c'$) are decidable.
\end{proof}

\begin{remark}\label{r:fixedtargetclosure}
Proposition~\ref{p:torus} is an instance of the closure of fixed-target degree sets under
self-degrees (Lemma~\ref{l:elementary}(2)): $D(T^n,T^n)=\ZZ$ forces every $D(M,T^n)$ to be an ideal, and
then computability of the generator is all that is needed. More generally, if $D(N,N)$ contains a
$d$ with $|d|\ge2$, then no $D(M,N)$ is a finite set other than $\{0\}$, and the index problems of
Theorem~\ref{thm:E} change accordingly. For the Heisenberg target $Y$ of Peng \cite{Peng03117}, whose
self-degrees are the squares, the degree sets are exactly the c.e.\ sets containing $0$ that are closed
under multiplication by squares \cite[Theorem~1.3]{Peng03117}; there ``finite'' and ``$=\{0\}$'' coincide, while
membership of a fixed degree is still $\Sigma^0_1$-complete \cite[Theorem~1.1]{Peng03117}.
\end{remark}
\section{Further remarks and open problems}\label{s:open}

\subsection{Low dimensions}
The table at the end of Section~\ref{s:dimensions} leaves the following open.

\begin{question}\label{q:lowdim}
Is there a universal target of dimension $n$ for some $n\in\{3,\dots,8\}\cup\{10,11,12,14,15,16,18\}$? Is
there a symmetric universal target of dimension $n\in\{3,\dots,6\}\cup\{8,9,10,12,13,14\}$?
\end{question}

The third part of Question~\ref{q:ganz} asks whether symmetric c.e.\ sets occur below dimension $8$;
Theorem~\ref{thm:B} gives dimension $7$ with a fixed target, so the remaining range is $3\le n\le6$ for
the realization of all symmetric c.e.\ sets with varying targets.

Two features of our construction cost dimensions. First, the sign detection of
Theorem~\ref{t:rigidity} needs a Jordan block of size $m\ge3$, so a fibre of dimension $2m+1\ge7$.
For $m=2$, commuting unipotent matrices in $\SL_2(\ZZ)$ are powers of a single
transvection, and our mod-$3$ argument, which compares the coefficients of $J^2$, has nothing to
compare. Second, the base surface contributes two dimensions; it
carries the rigidity (Lemma~\ref{l:surface}) and the central extension that fixes the base degree
(Lemma~\ref{l:surfacerel}). Replacing the surface by a circle loses both.

In dimension $3$, Proposition~\ref{p:lowdim} shows that a universal target is a connected sum of
at least two prime manifolds, each with infinite self-degree set, while its own self-degree set is
$\{0,1\}$. Connected sums of manifolds with infinite self-degree sets can have finite ones
\cite[Section~1]{DSW10}, so this is not contradictory.

\begin{question}\label{q:dimthree}
Is there a closed oriented $3$-manifold $N$ such that $\{D(M,N)\}$ is the class of all c.e.\ subsets
of $\ZZ$ containing $0$? Is there one realizing all symmetric ones?
\end{question}

By Peng's theorem \cite{Peng03117}, Heisenberg targets realize exactly the c.e.\ sets closed under
multiplication by squares. Connected sums of such targets with other prime manifolds are the
natural candidates.

\subsection{Simply connected targets}
A universal target has self-degree set $\{0,1\}$ (Proposition~\ref{p:necessary}). Simply connected
inflexible manifolds were first obtained from examples of Arkowitz and Lupton
\cite[Examples~5.1 and~5.2]{AL00} (see \cite[Section~6.2]{CL15}); further examples are due to Crowley
and L\"oh \cite{CL15}, Costoya and Viruel \cite{CV14}, who realized every finite group as the group of
homotopy self-equivalences of an elliptic space, and Amann \cite{Amann11}. Degree sets into simply connected targets were used in \cite[Theorem~10.13]{Ganz00860} to
realize all sets $T(G)$, and these sets are always closed under multiplication by the self-degrees of
the target.

\begin{question}\label{q:simplyconnected}
Is there a simply connected universal target? Is there a universal target with finite fundamental
group?
\end{question}

Rationally, a simply connected target $N$ with $D(M,N)$ infinite for some $M$ cannot have a
self-map of degree $d$ with $|d|\ge2$ if it is universal, so its minimal model must admit no grading
automorphism that acts nontrivially on the fundamental class. Such models exist in abundance
\cite{CL15,Amann11}, so rational homotopy theory alone does not exclude simply connected universal
targets.

\subsection{Universal sources and two-variable problems}
\begin{question}\label{q:source}
Is there a closed manifold $M$ such that $\{D(M,N)\}$, as $N$ ranges over closed oriented manifolds of
the dimension of $M$, is the class of all c.e.\ sets containing $0$?
\end{question}

In dimension $3$ the answer is negative:

\begin{proposition}\label{p:nosource3}
For every closed oriented $3$-manifold $M$ there is a c.e.\ set $A\ni0$ which is not of the form
$D(M,N)$.
\end{proposition}

\begin{proof}
By Liu's finiteness theorem \cite[Corollary~1.3]{Liu20}, $M$ admits maps of degree $\pm1$ onto only
finitely many closed orientable $3$-manifolds up to homeomorphism. The sets $A_j=\{0,1,j\}$, $j\ge2$,
are pairwise distinct c.e.\ sets. If each were a degree set $D(M,N_j)$, then $M$ would have a map of
degree $1$ to every $N_j$, and the $N_j$ would be pairwise non-homeomorphic as oriented manifolds,
because their degree sets differ (Lemma~\ref{l:elementary}(4)). Forgetting orientations at most halves
this infinite family, a contradiction.
\end{proof}

We do not know the answer in dimensions $n\ge4$.

The construction of this paper uses the source to encode the set and the target to fix the arithmetic; reversing the roles
would require targets that encode the set.

A related problem concerns the \emph{joint} realization of several degree sets.

\begin{question}\label{q:joint}
Given c.e.\ sets $A_1,\dots,A_r$ containing $0$, is there a source $M$ with $D(M,N_i)=A_i$ for a fixed
family of targets $N_1,\dots,N_r$? More ambitiously, is every c.e.\ subset of $\ZZ^r$ of the form
$\{(\deg f_1,\dots,\deg f_r)\}$ for suitable fixed targets, where the $f_i$ run over maps
$M\to N_i$ that are compatible in a prescribed sense?
\end{question}

The circuit group of Section~\ref{s:universal} can be adapted to products $N\times N'$ of universal
targets, but the product theorem \cite{NWW23} then forces the degree set to be a product set.

\subsection{Self-degree sets}
The self-degree set $D(N,N)$ is a multiplicative monoid containing $0$ and $1$; it is c.e.\ by
\cite[Proposition~A.1]{LU23}. Which c.e.\ multiplicative monoids occur? Self-degree sets of
$3$-manifolds were determined for large classes in \cite{SWWZ12}; the realization problem for
self-degree sets in general is discussed in \cite{NSTWW24,Neofytidis26}.

\begin{question}\label{q:selfdegree}
Is every c.e.\ multiplicative submonoid of $\ZZ$ containing $0$ the self-degree set of a closed
manifold?
\end{question}

Our methods do not apply directly, because the self-degree set of the target is constrained by
rigidity. A possible approach is to use a universal target $N$ and a source of the form
$N\#M_S$ and to replace $D(N\#M_S,N)$ by $D(N\#M_S,N\#M_S)$; controlling the self-maps of a connected
sum is however a different problem \cite{DSW10}.

\subsection{The multiplier}
The integer $k$ of Theorem~\ref{t:sourcedegree} measures the failure of the rational class $b$ to be
an integral fundamental class with the prescribed fundamental group. Our construction is
indifferent to $k$, since the $k-1$ bit summands absorb residues. A direct construction of a source
$M$ with $\pi_1M\cong\Lambda_m$ and $D(M,N_m)=\ZZ$ would shorten the proof of Theorem~\ref{thm:A} and
the dimension count in Example~\ref{ex:Zle1}.

\begin{question}\label{q:k}
What is the smallest $k\ge1$ such that $k\ZZ=D(M,N_3)$ for a closed $9$-manifold $M$ with
$\pi_1M\cong\Lambda_3$ inducing a $\pi_1$-isomorphism to $B_3$?
\end{question}

\subsection{Nilmanifold targets}
Nilmanifolds are natural targets: degrees of maps between them are determinants of Lie algebra
maps (Lemma~\ref{l:nildegree}), maps from a nilmanifold into a nilmanifold are classified by
homomorphisms of lattices, and the self-degree sets of nilmanifolds can be finite
(\cite{Belegradek03} for related rigidity phenomena). However, a nilmanifold target can never be a
universal target in our sense if its Lie algebra is graded (Corollary~\ref{c:notuniversal}).

\begin{question}\label{q:nil}
Is there a nilmanifold $N$, necessarily with non-graded (for example characteristically nilpotent)
Lie algebra, that is a universal target? For nilmanifolds $M$ and $N$ of the same dimension, is the
set $D(M,N)$ decidable uniformly in $M$ and $N$?
\end{question}

For maps between nilmanifolds, $D(M,N)$ is the set of values of $\det L_\phi$ over all Lie algebra
maps $L_\phi$ induced by lattice homomorphisms, which is the set of values of a polynomial on the
integral points of an affine variety. By the MRDP theorem such sets can be arbitrary c.e.\ sets in
general, but the varieties arising from lattice homomorphisms are very special; for tori the set is a
subgroup (Proposition~\ref{p:torus}).

\subsection{What the construction does not use}
We close with some remarks on the ingredients. The proof of Theorem~\ref{thm:A} does not use the
classification of maps between nilmanifolds or any rational homotopy theory beyond Nomizu's theorem;
it does use Thom's realization theorem, and so the source $M_0$, unlike $N$, is not explicit. The
undecidability in Theorem~\ref{thm:E} is inherited from the MRDP theorem via the arithmetic circuit,
as in \cite{Ganz00860,Peng03117}. The torus result Proposition~\ref{p:torus} shows that some form
of non-commutativity of the target fundamental group is necessary for undecidability. It would be
interesting to know whether non-amenability or asphericity of the target can be dropped, that is,
whether there are universal targets with polynomial growth fundamental group of small dimension.

\subsection{Finite verifications}\label{ss:checks}
The algebraic identities used for $m=3$ were also confirmed by a direct finite computation in exact
integer arithmetic, independent of the proofs above: the commutation $T_1T_2=T_2T_1$ and the
integrality of $T_1^{-1}$; the expansion of $D_3$ into $4$ monomials and the vanishing of its Lie
algebra boundary (Lemma~\ref{l:cycleD}(1)); the invariance of $D_3$ under $T_1$ and $T_2$
(Lemma~\ref{l:cycleD}(2)); the occurrence of $C_3$ in every monomial (Lemma~\ref{l:cycleD}(3)); the
degree formula of Lemma~\ref{l:cycleD}(4) for forty random choices of $\lambda,\mu,n,B_0$ and central
components; and, for the sign detection of Theorem~\ref{t:rigidity}, an exhaustive search over
integral upper triangular $3\times3$ matrices $B_0$ with entries of absolute value at most $4$ and
exponents $|b|\le4$, which found $918$ solutions of $B_0T_1B_0^{-1}=T_1^{a}T_2^{b}$,
$B_0T_2B_0^{-1}=T_2$ with $a=1$ and none with $a=-1$.

\end{document}